\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks, linkcolor={red!50!black}, citecolor={blue!50!black}, urlcolor={blue!75!black},
pdftitle={Quadratic Growth and Conserved Quantities in Affine-Affine T-Systems},pdfauthor={JiaRui Fei},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\ord}{ord}

\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.15em#1}}

\allowdisplaybreaks[2]
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Quadratic growth in affine--affine $T$-systems]
{Quadratic Growth and Conserved Quantities\\ in Affine--Affine $T$-Systems}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}
\date{}

\begin{document}
\begin{abstract}
We prove the conjecture of Galashin and Pylyavskyy on quadratic growth of logarithms in affine--affine $T$-systems. For positive initial data, the coordinate logarithms divided by the square of time converge in both time directions to the same positive multiple of the common Perron vector. We determine the minimum of this coefficient and recover the limiting Newton polytopes from its asymptotics along rays in logarithmic coordinates. The proof applies to symmetrizable pairs and uses no classification.

A rational function satisfies a linear recurrence precisely when it is homogeneous of degree zero for the Perron labeling and its forward iterates are regular on a common nonempty open set. For a function of degree zero, periodicity is equivalent to the existence of a common Laurent denominator for the iterates in both directions. In the upper cluster algebra the periodic elements are precisely those of degree zero.

A nonperiodic rational function satisfying a recurrence exists exactly when two rows of the difference of the adjacency matrices are opposite. This is also the criterion for a nonperiodic rational time-dependent conserved quantity. In this case the exchange ratios have least common period $2$, $8$ or $10$, and a single invariant Laurent polynomial determines the growth coefficient, the limiting Newton polytopes and the minimal recurrence polynomials at a common step.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Consider the recurrence on a cycle of $r\ge2$ sites
\[ z_i(j+1)z_i(j-1)=z_i(j)^2+z_{i-1}(j)z_{i+1}(j),\qquad i\in\Z/r\Z . \]
If all initial values $z_i(0),z_i(1)$ are one, then
$z_i(j)=2^{j(j-1)/2}$. We prove that for arbitrary positive
initial values the limit of $j^{-2}\log z_i(j)$ exists and is
independent of the site. Its minimum is $(\log 2)/2$, attained
precisely when the data are constant on each initial layer.

For two sites we can also find a geometric progression. Write
$P_j=z_0(j)z_1(j)$ and $R_j=z_0(j)/z_1(j)$. Then
\[ R_{j+2}=R_j^{-1},\qquad \frac{P_{j+1}P_{j-1}}{P_j^2}=(R_j+R_j^{-1})^2 . \]
Thus the successive values of $P_{2n+1}/P_{2n}$ have common ratio
$(R_0+R_0^{-1})^2(R_1+R_1^{-1})^2$. On a cycle with at least three
sites, no nonperiodic rational function of two successive layers
has this property, even if we advance by a fixed multiple of
two time units.

\medskip
\noindent\textbf{The conjecture.}
Galashin and Pylyavskyy conjectured that for an affine--affine
bipartite recurrent quiver and positive initial data, the logarithm
at each vertex, divided by the square of time, has a positive limit
\cite[Definition~1.6 and Conjecture~1.7(3)]{GPA}. They proved this
for periodic reductions of the octahedron recurrence and for affine
twists \cite[Corollary~3.3 and Theorem~8.9(2)]{GPA}.
We prove the conjecture for all such quivers and extend it to
symmetrizable pairs of matrices.

For affine--finite systems \cite[Theorem~A]{Z} gives a linear
recurrence with conserved coefficients for every element of
the upper cluster algebra. At a generic positive point such a
recurrence permits at most exponential growth. Quadratic growth
of the logarithms rules it out for the individual coordinates
in affine--affine type. We will determine exactly which rational
functions still satisfy linear recurrences.

\medskip
\noindent\textbf{The $T$-system.}
Let $A,B$ be commuting $d\times d$ matrices with nonnegative
integer entries and a common \emph{symmetrizer}, a positive diagonal
matrix $D$ such that $DA$ and $DB$ are symmetric. Join vertices
$i,k$ by a red edge if $A_{ik}>0$ and by a blue edge if $B_{ik}>0$.
We require the supports of $A,B$ to be disjoint and their union
to be a connected bipartite graph with vertex colors
$\epsilon_i\in\{0,1\}$. We call $(A,B)$ an
\emph{affine--affine pair} if there is a vector $\delta>0$ with
$A\delta=B\delta=2\delta$. This vector spans the Perron eigenspace
of $A+B$. Since the eigenspace is a rational line, we may and do
choose $\delta$ primitive and integral. We call $\delta_i$ the
\emph{label} of $i$. Set $C=A-B$ and $K=\ker C$. We write $L_i$ for the $i$th row
of any matrix $L$.

The \emph{$T$-system} of $(A,B)$ has initial values
$X_i(\epsilon_i)=x_i$ and exchange relations
\[ X_i(j+1)X_i(j-1)=\prod_k X_k(j)^{A_{ik}}+\prod_k X_k(j)^{B_{ik}},\qquad j\not\equiv\epsilon_i\bmod 2 . \]
One step of the birational map $F$ updates the vertices of color
zero and then those of color one. Thus $(F^n(x))_i=X_i(2n+\epsilon_i)$
for $n\in\Z$. A \emph{character} of the torus $(\C^\times)^d$
is a monomial $x^\alpha=\prod_k x_k^{\alpha_k}$ with
$\alpha\in\Z^d$. For an integer matrix $L$ with $d$ columns, write
$(x^L)_i=x^{L_i}$.
The two monomials in the exchange relation at $i$ have ratio
$x^{C_i}$ when evaluated at $x$. We call the entries of $x^C$
the \emph{exchange ratios}.
Write $\C(x)=\C(x_1,\ldots,x_d)$ and, for a ring $R$,
$R[x^{\pm1}]=R[x_1^{\pm1},\ldots,x_d^{\pm1}]$.

The cycle in the opening example has $2r$ vertices, one for
each site in each of the two initial layers. A double red edge joins
the two copies of each site. Blue edges join each site to its two
neighbors in the other layer, counted with multiplicity. Here
$\delta=\one$, the all-ones vector, and the two off-diagonal
blocks of $C$ are both the Laplacian of the cycle.

For a bipartite quiver without loops or oriented two-cycles,
color each arrow red or blue according as its tail has color
zero or one. Forgetting the orientations gives symmetric
adjacency matrices $A,B$, with multiplicities. The quiver is
\emph{recurrent} if simultaneous mutation at the vertices of
either color reverses every arrow. This is equivalent to $AB=BA$.
For a connected recurrent quiver, the labeling condition in
Conjecture~1.7(3) is precisely the affine--affine condition
\cite[Corollary~2.15 and Proposition~2.20]{GPA}. Disconnected
quivers evolve component by component.

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{Growth at positive points.}
Throughout the paper $(A,B)$ is an affine--affine pair.
We take logarithms and exponentials of vectors coordinatewise.

\begin{maintheorem}\label{thm:growth}
There are an integer $h_K\ge1$ and a continuous function
$c\colon\R_{>0}^d\to\R_{>0}$ such that, locally uniformly for $x>0$,
\[ \lim_{|n|\to\infty}\frac{\log F^n(x)}{n^2}=\lim_{|n|\to\infty}\frac{\log F^{n+h_K}(x)-\log F^n(x)}{2h_K n}=c(x)\delta . \]
Moreover, $c(e^w)=\widehat c(Cw)$ for a convex function $\widehat c$
on $C\R^d$ with compact sublevel sets and a unique minimizer.
\end{maintheorem}

We specify $h_K$ in \eqref{eq:period-k} in terms of the spectrum
of $A$ on $K$. The first limit gives $c\circ F=c$. Thus the
logarithms of the exchange ratios stay in a compact level set
of $\widehat c$ along each positive orbit.
Proposition~\ref{prop:affine-min} gives the minimum of $c$ and
estimates how fast $c$ increases away from the minimizing set.
On the cycle one step advances $j$ by two. Thus the minimum of
$c$ is $2\log 2$, four times the minimum in layer time
(Example~\ref{ex:cycle}).

\medskip
\noindent\textbf{Degrees and Newton polytopes.}
Each coordinate of every iterate of $F$ is a Laurent polynomial
(Section~\ref{sec:layers}). For a nonzero Laurent polynomial
$f=\sum_\alpha c_\alpha x^\alpha$ the \emph{Newton polytope}
$\mathcal N(f)$ is the convex hull of the exponents with
$c_\alpha\ne0$. Its support function gives the \emph{weight}
$h_f(w)=\max_{c_\alpha\ne0}\langle\alpha,w\rangle$.
The \emph{width} in direction $w$ is $h_f(w)+h_f(-w)$.
Here and in $K^\perp$ we use the ordinary Euclidean inner product.
We assign a weight to a rational function by
$h_{f/g}=h_f-h_g$. This is well defined since the \emph{leading
form} of a Laurent polynomial, the sum of its terms of maximal
weight, is multiplicative. The leading form of a quotient is
the quotient of the leading forms. For a tuple $G$ of nonzero rational
functions write $T_G=(h_{G_i})_i$.

We take the \emph{projective degree} of a rational map in the chart
$[1:x_1:\cdots:x_d]$, that is, the common degree of a homogeneous
representation with no common factor. For a rational function
we take the larger of the degrees of its numerator and denominator
in lowest terms. A \emph{quadratic quasi-polynomial} agrees with a possibly
different quadratic polynomial on each residue class modulo
a fixed positive integer.

\Needspace{13\baselineskip}

\begin{maintheorem}\label{thm:degree}
The projective degrees of $F^n$ and the degrees of its individual
coordinates are eventually quadratic quasi-polynomials in each
time direction. For each of these sequences the leading coefficient
is positive and independent of both the residue class and the
direction. There is a compact convex set $\mathcal P\subset K^\perp$
containing a neighborhood of zero in $K^\perp$ such that, in
Hausdorff distance,
\[ \lim_{|n|\to\infty}n^{-2}\mathcal N((F^n)_i)=\delta_i\mathcal P . \]
For rational $w$ we can compute the support function $\psi(w)$
of $\mathcal P$ by a finite sum over a periodic orbit.
Moreover, $\psi$ is the \emph{recession function} of
$w\mapsto c(e^w)$. For all $v,w\in\R^d$,
\[ \psi(w)=\lim_{t\to+\infty}\frac{c(e^{v+tw})-c(e^v)}{t}. \]
\end{maintheorem}

For the cycle with $r$ sites, Proposition~\ref{prop:cycle-deg}
gives the exact degrees. The leading coefficient of $\deg F^n$
is $8r/(r+2)$. Already for $r=2$ the projective degree can exceed
every coordinate degree. After one step the largest coordinate
degree is six, but clearing the denominators of all four
coordinates gives $\deg F=7$.

Quadratic growth is the smallest possible superlinear order for
birational maps with Laurent iterates in both directions and
logarithmic Jacobian $\pm1$ \cite[Corollary~1.2]{Gap}.
We recall the Jacobian convention in Section~\ref{sec:layers}.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Periodicity.}
A rational function $f$ is \emph{periodic} if $f\circ F^k=f$ for
some $k\ge1$ and \emph{invariant} if $f\circ F=f$.
A \emph{time-dependent conserved quantity} is multiplied after
a fixed number of steps by a function invariant under that
iterate. Galashin and Pylyavskyy conjectured the existence of
nontrivial examples and constructed them for affine twists
\cite[Conjecture~9.4 and Proposition~9.6]{GPA}. The conjecture
does not specify a function class. Smooth examples always exist
on the positive torus (Remark~\ref{rem:smooth}). We ask when
there is a nonperiodic rational example.

For a character $x^\alpha$ let $p=\sum_i\delta_i\alpha_i$ and
$q=\sum_{\epsilon_i=1}\delta_i\alpha_i$. Both weights vanish
precisely when the weighted exponents sum to zero on each color.

\Needspace{16\baselineskip}
\begin{maintheorem}\label{thm:affine-conserved}
The following conditions are equivalent.
\begin{enumerate}
\item Two rows of $C$ are negatives of one another.
\item All the exchange ratios $x^{C_i}$ are periodic.
\item Up to units, only finitely many irreducible factors in
$\C[x^{\pm1}]$ occur among the coordinates
of all iterates $F^n$, $n\in\Z$.
\item There are $f,g\in\C(x)^\times$ and an integer $r\ge1$
such that $f$ is nonperiodic and
\begin{equation*}\tag{$*$}\label{eq:affine-conserved}
 f\circ F^r=fg,\qquad g\circ F^r=g .
\end{equation*}
\item Every character with $p=q=0$ is periodic.
\end{enumerate}
When these conditions hold, we can take $r=1$ and $g$ a nonconstant
invariant Laurent polynomial with integer coefficients. The least
common period $e$ of the exchange ratios is $2$, $8$ or $10$, with
$e=2$ exactly when $A^2=B^2$. All three values occur.
When the conditions fail, every coordinate of every iterate is
squarefree in the Laurent polynomial ring.
\end{maintheorem}

Under these conditions the characters in (5) have least common
period $h=\operatorname{lcm}(e,h_K)$ (Theorem~\ref{thm:weights}).
For $e>2$ we derive $e$ from the half-turn of a finite
$T$-system of type $A_3\otimes A_3$ or $A_4\otimes A_4$ with
frozen coefficients. Proposition~\ref{prop:joint} gives a
spectral formula for $e$. Up to relabeling and interchange of
$A,B$, nine pairs have $e=8$ and one has $e=10$
(Corollary~\ref{cor:ten}).

On the two-site cycle the rows of $C$ within each color are
opposite. For $r\ge3$ each row has one entry $2$ and two entries
$-1$, so no two are opposite.

If the rows of $C$ can all be paired with their negatives,
each application of $F$ inverts the exchange ratios. Up to
relabeling and reversal of all arrows, exactly five quivers
have periodic ratios without such a pairing
(Proposition~\ref{prop:opposite} and Table~\ref{tab:affine-periods}).

\medskip
\noindent\textbf{Linear recurrences.}
Write $f_n=f\circ F^n$. A \emph{linear recurrence
at step $s$} is a relation
\[ \sum_{j=0}^m a_j f_{n+sj}=0\qquad(n\in\Z),\qquad a_j\in\C(x),\quad a_0a_m\ne0,\quad s,m\ge1 . \]
We call $m$ the \emph{order} and take $s=1$ unless specified.
Replacing $T$ by $T^s$ in the recurrence polynomial $\sum_j a_jT^j$
gives a recurrence at step one. For $f\ne0$ the monic polynomial
of least degree giving a recurrence at step $s$, if it exists, is unique by subtraction
and a shift of the index. Composing with $F$ and shifting shows
that its coefficients lie in the fixed field $\C(x)^F$. We call
it the \emph{minimal polynomial at step $s$}.

We call $f$ \emph{homogeneous of degree zero} if
$f(t^\delta x)=f(x)$, where $(t^\delta x)_i=t^{\delta_i}x_i$.
A \emph{common Laurent denominator} for a family of rational
functions is a nonzero Laurent polynomial whose product with
each member is Laurent. In affine--finite type, regularity of
the forward iterates on a common nonempty Zariski open set
characterizes linear recurrences \cite[Theorem~A]{Z}.
We test regularity in the initial variables after cancellation.

\Needspace{26\baselineskip}
\begin{maintheorem}\label{thm:affine-shear}
Let $f\in\C(x)^\times$.
\begin{enumerate}
\item $f$ satisfies a linear recurrence if and only if it is
homogeneous of degree zero and the $f_n$ for $n\ge0$ are regular
on a common nonempty Zariski open subset of the initial torus.
\item $f$ is periodic if and only if it is homogeneous of degree
zero and the $f_n$ for $n\in\Z$ have a common Laurent denominator.
\end{enumerate}
If $C$ has no opposite rows, every $f$ satisfying a linear
recurrence is periodic. A single power of $F$ fixes all such $f$.

If $C$ has opposite rows, let $h$ be the least common period of
the characters with $p=q=0$. There are unimodular monomial
coordinates $(z,v,u)$ in which
\[ F^h(z,v,u)=(z,v g_1(z),uv^k g_2(z)),\qquad g_1,g_2\in\Q(z)^\times . \]
The entries of $z$ form a basis of the lattice of characters with
$p=q=0$. The weights of $v$ are $(0,q_v)$ with $q_v\in\{1,2\}$,
and $k=2h/q_v$. The periodic functions form the field $\C(z)$.
The functions satisfying a linear recurrence form the ring
$\C(z)[v^{\pm1}]$. For $f=\sum_{j\in J} b_j(z)v^j$ with
$J\subset\Z$ finite and nonempty and all $b_j\ne0$, the minimal
polynomial at step $h$ is
$\prod_{j\in J}(T-g_1^j)$. The least order over all steps is $|J|$.

In the original variables $x$, the multiplier $g_1$ is an
$F$-invariant Laurent polynomial with a zero on the unit torus.
Its Laurent expansion in every cluster has integral coefficients.
It determines the growth rate and the limiting Newton polytopes by
\[ c(x)=\frac{\log g_1(x)}{h q_v}\quad(x>0),\qquad \mathcal P=\frac{\mathcal N(g_1)}{h q_v}. \]
\end{maintheorem}

Thus a nonperiodic rational function satisfying a linear recurrence
exists exactly under the conditions of Theorem~\ref{thm:affine-conserved}.
In this case $\mathcal P$ is a rational polytope. For the
logarithmic Mahler measure $m$, the polynomial $g_1$ also
gives the quadratic coefficient $m(g_1)/(h q_v)$ of
$m((F^n)_i)/\delta_i$ \cite[Theorem~5.1]{AM}.

For each of the five exceptional quivers,
Proposition~\ref{prop:five-products} expresses $g_1$ and every
quotient $(F^{n+h})_i/(F^n)_i$ in terms of Laurent polynomials
obtained by at most four color updates.

\medskip
\noindent\textbf{The upper cluster algebra.}
On the upper cluster algebra we may take the common
denominator in Theorem~\ref{thm:affine-shear}(2) to be $1$.
Let $\Sigma=\operatorname{diag}((-1)^{\epsilon_i})$. The two color
updates defining $F$ are cluster mutations for the coefficient-free
exchange matrix $C^{\mathsf T}\Sigma$ (Section~\ref{sec:layers}).
The \emph{upper cluster algebra} $\mathcal U$ is the intersection
of the rings $\C[(x')^{\pm1}]$ over all clusters $x'$
\cite[Definition~1.6]{BFZ}. We grade it by $\deg_\delta x_i=\delta_i$,
so a character has degree $p$ in the notation of
Theorem~\ref{thm:affine-conserved}.

\begin{maintheorem}\label{thm:upper}
The grading of $\mathcal U$ is nonnegative. For $0\ne f\in\mathcal U$
let $p_f=h_f(\delta)$ be the largest degree of a monomial of $f$.
Then
\[ \lim_{|n|\to\infty}n^{-2}\mathcal N(f\circ F^n)=p_f\mathcal P . \]
The following are equivalent.
\begin{enumerate}
\item The iterates of $f$ satisfy a linear recurrence.
\item The function $f$ is periodic.
\item Every monomial of $f$ has degree zero.
\end{enumerate}
\end{maintheorem}

The two-site cycle shows why Theorem~\ref{thm:affine-shear}(2)
requires both time directions. Here $h=2$, $q_v=1$ and $f=P_1/P_0$
has weights $(0,2)$. Thus $f_2=g_1^2f$, so the positive common
ratio in the opening example is $g_1$. All forward iterates
$f_n=g_1^n f$ are Laurent, but $f_{-n}$ has poles of unbounded
order along the factors of $g_1$. Mutating $z_0(0)$ introduces
a pole of $f$ along $z_0(1)^2+z_1(1)^2=0$, so $f\notin\mathcal U$.
For $r\ge3$ every rational function satisfying a linear recurrence
is periodic.

\medskip
\noindent\textbf{Outline of the proof.}
The eigenspaces of $(A+B)/2$ at $2$ and $-2$ account for the
quadratic term (Section~\ref{sec:layers}). Passing to exchange
ratios removes both. The main difficulty is to bound the remaining
motion in the \emph{tropical recurrence}, in which multiplication
becomes addition and addition becomes maximum. The weights of
the individual ratios need not be convex. In Section~\ref{sec:tropical}
we construct a convex invariant from the weights of the original
variables. We use it to bound degrees in Section~\ref{sec:degree}
and to control the ratios along positive orbits in
Section~\ref{sec:positive}. Integration over bounded invariant
sets then identifies the limit in Theorem~\ref{thm:growth}.
In Section~\ref{sec:upper} we combine the tropical recurrence
with volume preservation on the space of exchange ratios to prove
Theorem~\ref{thm:affine-shear}(2) for every affine--affine pair.
Taking the common denominator to be one gives the periodicity
criterion in Theorem~\ref{thm:upper}.

In Section~\ref{sec:returns} we follow prime divisors through
successive changes of cluster. This proves the equivalence of
(1)--(4) in Theorem~\ref{thm:affine-conserved} and, in the absence
of opposite rows, the recurrence criterion in
Theorem~\ref{thm:affine-shear}(1). These arguments require no
classification. Section~\ref{sec:chars} proves the equivalence
with (5) in Theorem~\ref{thm:affine-conserved} and determines
the periods, using a comparison of random
walks on affine diagrams in Appendix~\ref{app:diagrams}. In
Section~\ref{sec:exact} we finish the proof of
Theorem~\ref{thm:affine-shear} and compute $F^h$ for the five
exceptional quivers in Section~\ref{sec:products}.

\section{The recurrence for the exchange ratios}\label{sec:layers}

We write $e_i$ for the $i$th coordinate vector and $\one_J$ for
the indicator of a set $J$. For $t\in\R$ let $t_\pm=\max(\pm t,0)$.
We set $\log^+ t=\max(\log t,0)$ for $t>0$ and $\log^+0=0$.
We apply these conventions entrywise and use the sup norm
unless otherwise specified.
We write $f\ll g$ if $|f|\le c_0 g$ for a constant $c_0>0$, and
$f\asymp g$ if $f\ll g\ll f$. A positively homogeneous,
subadditive function is \emph{sublinear}. For a rational map $G$
of a torus to itself, its \emph{logarithmic Jacobian} is $\det J_G$,
where $J_G=((x_j/G_i)\partial G_i/\partial x_j)_{i,j}$.

Let $M=(A+B)/2$ and $E=C\R^d$. The matrices $A$ and $B$ are
self-adjoint for the inner product $\langle x,y\rangle_D=x^{\mathsf T}Dy$.
We use this inner product for all orthogonal projections of layer
vectors. We normalize $D$ by $\langle\delta,\delta\rangle_D=1$
and write $\xi=D\delta$. Each of $A,B,M$ has spectral radius two
since it sends $\delta$ to $2\delta$. By connectedness and
bipartiteness, the extreme eigenvalues $2,-2$ of $M$ are simple,
with eigenvectors $\delta$ and $((-1)^{\epsilon_i}\delta_i)_i$,
respectively. Both vectors lie in $K=\ker C$. Since $M$ commutes
with $C$, it preserves $E=K^{\perp_D}$, and its spectrum on $E$
lies in $(-2,2)$.

\step{Two staggered copies}
To give each layer $X_j$ an entry at every vertex, we evolve
two copies of the $T$-system from independent tuples $X_0=x$
and $X_1=y$. The entries $X_{j,i}$ with $j\equiv\epsilon_i\bmod2$
give the $X_i(j)$ of the introduction. The others form the second
copy. The recurrence and its one-layer shift $\mathcal F$ are
\[ X_{j+1}X_{j-1}=X_j^A+X_j^B,\qquad \mathcal F(x,y)=(y,(y^A+y^B)/x), \]
with componentwise products and quotients.

Each $X_{j,i}$ is a Laurent polynomial with nonnegative integer
coefficients in the initial cluster, or in any cluster obtained by
one mutation. Indeed, take the exchange matrix
$\left(\begin{smallmatrix}0&-C^{\mathsf T}\\ C^{\mathsf T}&0\end{smallmatrix}\right)$
with skew-symmetrizer $\operatorname{diag}(D^{-1},D^{-1})$.
We can scale the latter to have integral entries since adjacent
diagonal weights have rational ratios and the graph is connected.
The mutations at the $x$-vertices commute. Together they add
$A^{\mathsf T}B^{\mathsf T}-B^{\mathsf T}A^{\mathsf T}=0$
to the submatrix on the $y$-vertices and negate the two
off-diagonal submatrices. Interchanging the layers now restores
the exchange matrix. The claim follows from the Laurent phenomenon
\cite[Theorem~3.1]{FZ} and positivity \cite[Theorem~4.10]{GHKK}.
The first copy has exchange matrix $C^{\mathsf T}\Sigma$.
On the two copies $\mathcal F^2$ acts by $F$ and $F^{-1}$,
respectively. In particular $F$ permutes the clusters and
preserves $\mathcal U$. The exchange formula gives logarithmic
Jacobian $\pm1$ for both $\mathcal F$ and $F$.

\step{Exchange ratios}
Set $Y_j=X_j^C$. In the seed $(X_{j-1},X_j)$ its entries
are the $\widehat y$-variables
of \cite[Proposition~3.9]{FZIV} at the vertices about to be mutated.
Factoring $X_j^B$ out of the exchange relation and using $BC=CB$
gives the closed recurrence
\begin{equation}\label{eq:affine-ratio}
 Y_{j+1}Y_{j-1}=Y_j^B(1+Y_j)^C .
\end{equation}
For positive initial data write $u_j=\log X_j$ and
$v_j=Cu_j=\log Y_j$. With $\varphi(t)=\log(2\cosh(t/2))$,
the two recurrences become
\begin{equation}\label{eq:affine-log}
 u_{j+1}+u_{j-1}=Mu_j+\varphi(v_j),\qquad
 v_{j+1}+v_{j-1}=Mv_j+C\varphi(v_j).
\end{equation}

We also use the \emph{tropical $T$-system}, in which $u_j$ is the
vector of weights of the entries of $X_j$ for given initial weights
$u_0,u_1$. Then $v_j=Cu_j$ gives the weights of the ratios.
Positivity makes the weight of the sum in each exchange the
maximum of the two weights, as in \cite[Lemma~6.3]{GPZ}
and \cite[Proposition~2.22]{GPA} for quivers. Thus
\eqref{eq:affine-log} holds with $\varphi(v_j)$ replaced by
$|v_j|/2$.

\step{The quadratic term for one copy}
For any vector $u$ let $u^{(j)}$ denote its restriction to color
$j\bmod2$, extended by zero. To follow a single copy in
\eqref{eq:affine-log} we take $u_j^{(j)}$ and the forcing term
$\varphi(v_j)^{(j+1)}$, or $|v_j^{(j+1)}|/2$ for weights.
The next lemma separates the possible quadratic growth from
the contribution of the other eigenspaces.

\begin{lemma}\label{lem:projection}
Suppose $u_j=u_j^{(j)}$ and $u_{j+1}+u_{j-1}=Mu_j+f_j$.
Let $s_j=\xi^{\mathsf T}u_j$. If the averages of $\norm{f_j}$
are bounded in both time directions, then
\[ s_{j+1}-2s_j+s_{j-1}=\xi^{\mathsf T}f_j,\qquad u_j=2s_j\delta^{(j)}+O(1+|j|). \]
If $\xi^{\mathsf T}f_j$ has time average $L$ in either direction,
then $n^{-2}(u_{2n+\epsilon_i})_i\to4L\delta_i$ in that direction.
For periodic $f_j$ the error before division by $n^2$ is $O(1+|n|)$.
\end{lemma}

\begin{proof}
The scalar recurrence follows from $\xi^{\mathsf T}M=2\xi^{\mathsf T}$.
The two extreme eigenspaces span the plane generated by
$\delta^{(0)},\delta^{(1)}$. These vectors have equal $D$-norm
since their sum and difference are orthogonal. Each squared
norm is $1/2$, so $u_j$ projects to $2s_j\delta^{(j)}$ on
this plane. On each remaining eigenspace the homogeneous
recurrence has two distinct characteristic roots on the unit
circle. Its solutions are bounded, so the contribution of the
forcing is at most a constant times the sum of $\norm{f_k}$ over
the intervening times. This gives the claimed linear bound.
Summing the scalar recurrence twice gives $s_j=Lj^2/2+o(j^2)$,
with error $O(1+|j|)$ for periodic forcing. We now take
$j=2n+\epsilon_i$.
\end{proof}

\section{Boundedness of the tropical exchange ratios}\label{sec:tropical}

For the tropical recurrence on $E$ define
\[ g(v)=Mv+\tfrac12 C|v|=Av_+-Bv_-,\qquad U(u,v)=(v,g(v)-u). \]
Thus $U$ advances two consecutive vectors of ratio weights by
one layer. It preserves volume on $E^2$ since, for fixed $v$,
the map $u\mapsto g(v)-u$ is a point reflection. Write
$\nu(v)=\tfrac12\xi^{\mathsf T}|v|$. In this section we use
the norm $\norm{(u,v)}=\nu(u)+\nu(v)$ on $E^2$.

\begin{proposition}\label{prop:bounded-ratios}
There is a constant $K_0$ such that $\norm{U^n X}\le K_0\norm X$
for all $X\in E^2$ and $n\in\Z$. Every orbit with rational initial
data is periodic.
\end{proposition}

Although the coordinates of $U$ need not be convex, the weights
of the original variables are support functions. We use them
to construct a sublinear invariant. We first study its zero set.

\begin{lemma}\label{lem:zero-space}
Let $p\colon E^2\to\R_{\ge0}$ be sublinear with
$p\circ U=\lambda p$ for some $\lambda>0$. Then $Z=\{p=0\}$
is a vector subspace and $p$ is constant on its cosets.
For each $i$ let $I_i$ consist of the indices $k$ for which $C_k$
is proportional to $C_i$. Write $a_I$ for the restriction of $a$
to $I$, extended by zero. If $(b,a)\in Z$, then
\begin{equation}\label{eq:affine-defect}
 (0,C|a_{I_i}|)\in Z\qquad\text{for every }i .
\end{equation}
\end{lemma}

\begin{proof}
First, $U$ has no invariant ray. Such a ray would give
$g(v)=(\mu+\mu^{-1})v$ for some $\mu>0$ and $v\ne0$.
Since $\xi^{\mathsf T}A=\xi^{\mathsf T}B=2\xi^{\mathsf T}$,
we have $\nu(g(v))\le2\nu(v)$. This forces $\mu=1$ and
equality in the triangle inequality. Hence $Av_+$ and $Bv_-$
have disjoint supports, giving $Av_+=2v_+$ and $Bv_-=2v_-$.
Both parts are nonzero since $\xi^{\mathsf T}v=0$. Their supports
thus contain a whole red component and a whole blue component,
respectively. But any two such components meet. Indeed,
commutation and nonnegativity allow us to replace any walk by
one with the same ends and all red steps first.

The set $Z$ is a closed convex cone invariant in both directions.
Suppose $z\in Z$ but $-z\notin Z$, and scale $z$ to have norm one.
On $Z\cap\{\norm x\le1\}$ consider
$x\longmapsto \norm x\,\frac{Ux}{\norm{Ux}}+(1-\norm x)z$,
with value $z$ at zero. The image lies in $Z$ and avoids zero
since $-z\notin Z$. Normalizing the values to have norm one
gives a continuous self-map of a compact convex set. By Brouwer's
fixed point theorem it has a fixed point, necessarily of norm one.
This point generates an invariant ray, a contradiction.
Thus $Z=-Z$, so $Z$ is a subspace and subadditivity makes
$p$ constant on its cosets.

Let $(b,a)\in Z$ and write $d_a(v)=g(v+a)-g(v)-g(a)$.
Since $p$ is constant on cosets of $Z$ and $p\circ U=\lambda p$,
we have $p(U(u+b,v+a)-U(b,a))=p(U(u,v))$. In other words,
$p(v,y+d_a(v))=p(v,y)$ for every $y=g(v)-u\in E$.
Iterating this identity, dividing by the number of iterations
and passing to the limit gives $(0,d_a(v))\in Z$.

Now choose $v\in E$ vanishing on $I_i$ with $|v_k|>|a_k|$
elsewhere. Indeed, writing $v=Cw$, we can choose $w$ in $\ker C_i$
outside the finitely many proper subspaces $\ker C_i\cap\ker C_k$
for $k\notin I_i$, and then scale $w$. Only the coordinates in
$I_i$ contribute to the second difference
\[ d_a(v)-d_a(v-a)=g(v+a)-2g(v)+g(v-a)=C|a_{I_i}| . \]
This proves \eqref{eq:affine-defect}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bounded-ratios}]
\step{A convex average}
For $X=(v_0,v_1)$ write $U^n X=(v_n,v_{n+1})$.
Choose $u_0,u_1$ lifting $v_0,v_1$ by a fixed linear right
inverse of $C$ on $E$, and evolve $u_j$ by the tropical
$T$-system. Since the second difference of $\xi^{\mathsf T}u_j$
is $\nu(v_j)$, summing twice gives
\[ L_m(X)=\sum_{j=1}^m(m+1-j)\nu(v_j) =\xi^{\mathsf T}\big(u_{m+1}-(m+1)u_1+mu_0\big). \]
The last expression shows that $L_m$ is sublinear. Indeed, each
coordinate of $u_{m+1}$ is a support function composed with a
linear map.

Let $k_n=\max_{\norm X=1}\norm{U^n X}$ for $n\ge1$.
Volume preservation gives $k_n\ge1$ and submultiplicativity
gives $\lambda=\lim_{n\to\infty}k_n^{1/n}=\inf_n k_n^{1/n}$.
For $0<t<1/\lambda$ define
\[ p_t(X)=(1-t)\sum_{j\ge1}t^{j-1}\nu(v_j)=(1-t)^3\sum_{m\ge1}t^{m-1}L_m(X). \]
These series converge uniformly on the unit ball. The second
expression shows that $p_t$ is sublinear.

If $\lambda>1$, the maxima of $p_t$ on the unit ball tend to
infinity as $t\uparrow1/\lambda$. Otherwise the second series
would converge at $1/\lambda$ on a basis and its negatives.
By subadditivity, the maximum of each $L_m$ on the unit ball
is at most a fixed constant times the sum of its values on these
vectors. Thus the series of maxima would converge as well,
contradicting $L_{n+1}(X)\ge\norm{U^n X}$ and $k_n\ge\lambda^n$.

Suppose now that the maxima are unbounded, allowing $\lambda=1$
as well. Choose a sequence $t\uparrow1/\lambda$ along which the
maxima tend to infinity and divide each $p_t$ by its maximum.
Subadditivity makes the normalized functions $1$-Lipschitz.
A subsequence converges locally uniformly to a nonnegative
sublinear function $p$ of maximum one on the unit ball.
The identity $t p_t(UX)=p_t(X)-(1-t)\nu(v_1)$ gives
$p\circ U=\lambda p$. On every bounded forward orbit the first
series gives a uniform bound for $p_t$, so $p$ vanishes there.

\step{Excluding divergence}
By Lemma~\ref{lem:zero-space}, $Z=\{p=0\}$ is a subspace.
Suppose $Z\ne\{0\}$. Call $i$ \emph{active} if $a_i\ne0$ for some
$(b,a)\in Z$. The two coordinate projections of $Z$ coincide by
invariance, so at least one index is active. We show that
$(0,Ce_i)\in Z$ for every active $i$.

Suppose $C_i=-cC_j$ with $c>0$. Disjointness of the supports
of $A,B$ gives $M_i=cM_j$. Thus $(MC)_i=c(MC)_j$ and
$(CM)_i=-c(CM)_j$. Since $MC=CM$, both rows vanish,
and $D$-symmetry gives $MCe_i=0$. Also
$C|Ce_i|=2CMe_i=0$. Hence $g(\pm Ce_i)=0$, so $(0,Ce_i)$ has
period four under $U$ and belongs to $Z$.

Otherwise all the rows indexed by $I_i$ are positive multiples
of $C_i$. By $D$-symmetry the corresponding columns are positive
multiples of $Ce_i$. Taking $(b,a)\in Z$ with $a_i\ne0$ in
\eqref{eq:affine-defect} gives $(0,Ce_i)\in Z$ in this case too.

Every neighbor $k$ of an active index $i$ is now active since
$(Ce_i)_k\ne0$. By connectedness, $Z$ contains $\{0\}\times E$.
As $U^{-1}(0,v)=(-v,0)$, we obtain $Z=E^2$, contrary to the
normalization of $p$.

If $Z=\{0\}$, then $p$ is comparable to the norm. In particular,
$\{p\le1\}$ has finite positive volume. The map $U$ takes it
onto $\{p\le\lambda\}$, so volume preservation and homogeneity
force $\lambda=1$. Hence every orbit is bounded. This too is
impossible since $p$ vanishes on bounded orbits.

\step{A uniform bound}
We have proved $\lambda=1$ and boundedness of the maxima of
$p_t$. As before we can take a locally uniform limit $p$ along
a sequence $t\uparrow1$, now without normalization. It satisfies
$p\circ U=p$. To see that its unit sublevel set is bounded,
write $B_4=\{\norm X\le4\}$ and
$\Omega_R=\{p\le1\}\cap\{\norm X\le R\}$. Since $U$ preserves
volume, $|\Omega_R\cap U^{-j}B_4|\le |B_4|$ for every $j$,
where $|\cdot|$ denotes volume on $E^2$. Pairing consecutive terms in the
first series for $p_t$ gives
\[ \int_{\Omega_R}p_t(X)\,dX \ge t(1-t)\sum_{k\ge0}t^{2k}\int_{\Omega_R}\norm{U^{2k+1}X}\,dX \ge\frac{4t}{1+t}\bigl(|\Omega_R|-|B_4|\bigr). \]
In the limit the left side is at most $|\Omega_R|$, so
$|\Omega_R|\le2|B_4|$ for all $R$. The convex set $\{p\le1\}$
has finite volume and contains a ball about zero. It must be
bounded, since otherwise the convex hulls of this ball with
points of the set would have arbitrarily large volume.

Thus $p$ is comparable to the norm, and invariance gives the
uniform bound. Finally, $g(v)=Av_+-Bv_-$
maps $m^{-1}\Z^d$ into itself for every positive integer $m$.
Every rational orbit is therefore finite and, by invertibility,
periodic.
\end{proof}

\section{Degrees and limiting Newton polytopes}\label{sec:degree}

\subsection{From tropical periods to quadratic growth}

We first prove the assertions of Theorem~\ref{thm:degree} about
degrees and Newton polytopes. For a tuple $G$ of nonzero Laurent
polynomials $G_1,\ldots,G_m$ in $d$ variables we use the formula
\begin{equation}\label{eq:degree-weight}
 \deg G=\max(0,\max_i h_{G_i}(\one))+\sum_{k=1}^d\max(0,\max_i h_{G_i}(-e_k)).
\end{equation}
Indeed, the sum gives the degree of the least common monomial
denominator. Clearing this denominator in $[1:G_1:\cdots:G_m]$
and homogenizing gives the formula, as in \cite[Lemma~2.1]{Entropy}.

\step{A bound for all weights}
For initial weights $u_0,u_1$, Proposition~\ref{prop:bounded-ratios}
bounds the forcing $|v_j|/2$ in the tropical version of
\eqref{eq:affine-log} by $O(\norm{u_0}+\norm{u_1})$ for every $j$.
On the eigenspace of $M$ for $\mu$ the homogeneous recurrence
has characteristic polynomial $t^2-\mu t+1$. Its solutions are
bounded for $|\mu|<2$ and grow at most linearly for $\mu=\pm2$.
Summing the contributions of the forcing terms therefore gives
\begin{equation}\label{eq:affine-degree}
 \norm{u_j}\ll (1+j^2)(\norm{u_0}+\norm{u_1}).
\end{equation}

\step{Rational weights}
For rational $u_0,u_1$ the sequence $v_j$ is periodic. So is
the projection of $u_j$ onto $E$, since $C|_E$ is invertible.
On $K$ we have $M=A$. The homogeneous update
$(u,v)\mapsto(v,Av-u)$ on $\R^d\times\R^d$ is an integral
automorphism. All its eigenvalues have modulus one since the
spectrum of $A$ lies in $[-2,2]$. Kronecker's argument now shows
that they are roots of unity. Indeed, the characteristic polynomials
of the powers have bounded integral coefficients, so only finitely
many eigenvalues occur among all powers.

For each eigenvalue $\lambda\in(-2,2)$ of $A|_K$ we can therefore
write $\lambda=2\cos(\pi r_\lambda)$ with $r_\lambda\in\Q\cap(0,1)$.
Writing $\operatorname{den}$ for the positive denominator in
lowest terms, let
\begin{equation}\label{eq:period-k}
 b_\lambda=\operatorname{den}(r_\lambda),\qquad
 h_K=\operatorname{lcm}_\lambda b_\lambda ,
\end{equation}
where the empty least common multiple is one. On these eigenspaces
the homogeneous update returns to the identity after $2h_K$ layers.

Take a multiple of $2h_K$ that is also a period of $v_j$.
Over this many layers the update on $K\times K$ is affine
with linear part $I+N$, where $N^2=0$. Indeed, only the double
roots $\pm1$ of the characteristic polynomials for $\lambda=\pm2$
can contribute to $N$. Since $(I+N)^m=I+mN$, iterating the
affine map gives polynomials of degree at most two on each
arithmetic progression, in both time directions.

Give one staggered copy initial weight $w\in\Q^d$ and the other
weight zero. Then $u_j=u_j^{(j)}$ and the scalar forcing in
Lemma~\ref{lem:projection} is $\nu(v_j)$. We can find a period
$p$ of $(v_j,v_{j+1})$ by iteration. Taking $j=2n+\epsilon_i$
for coordinate $i$ in the lemma gives
\begin{equation}\label{eq:affine-weight}
 \lim_{|n|\to\infty}n^{-2}T_{F^n}(w)=\psi(w)\delta,\qquad
 \psi(w)=\frac4p\sum_{j=1}^p\nu(v_j).
\end{equation}
In particular $\psi(-e_k)>0$ since $C$ has no zero column.
By \eqref{eq:degree-weight} the leading coefficient of the degree
of $(F^n)_i$ is $\delta_i(\psi(\one)+\sum_k\psi(-e_k))$.
For the degree of $F^n$ we replace $\delta_i$ by $\max_i\delta_i$.
We can take a common step for the progressions for the finitely
many weights $\one,-e_1,\ldots,-e_d$. On each progression every
maximum in the degree formula is eventually polynomial in either
direction.

\step{Real weights}
By \eqref{eq:affine-degree}, applied to the weights $\pm e_k$,
all exponents in the coordinates of $F^n$ are $O(n^2)$ for
$n\ne0$. Thus $n^{-2}T_{F^n}$ is uniformly Lipschitz.
By density, the limit in \eqref{eq:affine-weight} exists for all
real $w$, locally uniformly. Since each coordinate is a support
function, the extension of $\psi$ is sublinear.
Moreover $\psi(w)\asymp\norm{Cw}$. Indeed $v_0,v_1$ are the two
color restrictions of $Cw$, and Proposition~\ref{prop:bounded-ratios}
applied in both time directions gives
$\nu(v_j)+\nu(v_{j+1})\asymp\norm{Cw}$ uniformly in $j$.

By the supporting hyperplane theorem, $\psi$ is the support
function of the compact convex set
\[ \mathcal P=\{y\in\R^d:\langle y,w\rangle\le\psi(w)\text{ for all }w\in\R^d\}. \]
Since $\norm{Cw}$ is comparable to the Euclidean distance from
$w$ to $K$, the bounds on $\psi$ place $\mathcal P$ between
two balls of positive radii centered at zero in $K^\perp$.
The uniform convergence of support functions on the unit sphere
gives Hausdorff convergence of the rescaled Newton polytopes.
Indeed, two such functions differ by at most $\varepsilon$ precisely
when each convex set lies in the closed $\varepsilon$-neighborhood
of the other. We prove the recession formula in
Section~\ref{sec:positive}.

In particular, the largest exponent of $x_k$ and the negative
of its smallest exponent in $(F^n)_i$ have leading coefficients
$\delta_i\psi(e_k)$ and $\delta_i\psi(-e_k)$, respectively.
Both are positive. This gives zero algebraic entropy also in
the sense of \cite[Definition~1.3]{GPA}.

\step{Weights under composition}
For $f\in\C(x)^\times$ and $f_n=f\circ F^n$ we have
\begin{equation}\label{eq:pullback}
 h_{f_n}(w)=h_f(T_{F^n}(w)),\qquad
 \lim_{|n|\to\infty}n^{-2}h_{f_n}(w)=h_f(\delta)\psi(w).
\end{equation}
Indeed, take $w$ with rationally independent coordinates.
Each mutation along the orbit acts on the current weights by
a unimodular linear substitution. Thus rational independence
persists, the two exchange terms have different weights and
every iterated coordinate has leading coefficient one. Distinct
Laurent monomials then have distinct weights after substitution.
This proves the first identity for Laurent polynomials and hence
for quotients. Continuity extends it to every $w$. The limit
now follows locally uniformly from \eqref{eq:affine-weight},
since $h_f$ is continuous and positively homogeneous.

Two consequences will be useful. Every vertex coefficient of an
iterated coordinate is one, since some rationally independent
weight exposes that vertex. In particular these Laurent polynomials
are primitive. Also, if $f\circ F^s=\lambda f$ with
$\lambda\in\C^\times$ and $s\ge1$, then $\lambda$ is a root of
unity. At a fixed rationally independent weight the leading
coefficient of $f_{sn}$ must be a quotient of coefficients of the
numerator and denominator of $f$. Only finitely many such quotients
occur, whereas this coefficient is $\lambda^n$ times the leading
coefficient of $f$.

\subsection{Exact degrees for the cycle}

For the cycle of $r$ sites in the introduction, let $L$ be
the Laplacian, so $(Lu)_i=2u_i-u_{i-1}-u_{i+1}$ with indices
modulo $r$.

\begin{proposition}\label{prop:cycle-deg}
Let $p=r+2$. For $0\le s<p$ define
$\sigma_0=0$, $\sigma_1=-1$, $\sigma_s=(s-2)^2$ for $s\ge2$,
and $\tau_s=r\max(s-2,0)$. For integers $q\ge0$ extend the
sequences by
\[ \sigma_{qp+s}=\sigma_s+rq(2s+pq-2),\qquad \tau_{qp+s}=\tau_s+rq(2s+pq-2). \]
For $n\ge1$ and $j\in\{2n,2n+1\}$, each coordinate in layer $j$
has degree $1+\sigma_j+\sigma_{j+1}$. The projective degree is
\[ \deg F^{\pm n}=1+\tau_{2n+1}+\tau_{2n+2}=\frac{8r}{r+2}n^2+\frac{4r}{r+2}n+O_r(1). \]
\end{proposition}

\begin{proof}
Give the variable at site zero in layer one weight $-1$ and
all other variables weight zero. Write $u_j\in\Z^r$ for the
weights in layer $j$ and $v_j=Lu_j$. With $e_i$ denoting
the coordinate vector at site $i$ we have $u_0=0$, $u_1=-e_0$ and
\[ u_{j+1}-2u_j+u_{j-1}=(v_j)_-,\qquad v_{j+1}-2v_j+v_{j-1}=L(v_j)_-. \]
Let $d_k=2e_0-e_k-e_{-k}$. For these initial weights the sequence
$v_j$ has period $p$ and begins with
\[ v_0=0,\qquad v_1=-d_1,\qquad v_{k+2}=d_k\quad(0\le k\le r). \]
Indeed $v_2=0$ since $(v_1)_-=2e_0$, and $v_3=d_1$. For $1\le k<r$,
$(d_k)_-=e_k+e_{-k}$ and
$L(e_k+e_{-k})=d_{k+1}-2d_k+d_{k-1}$. Finally $d_r=0$ and
$d_{r-1}=d_1$, so $v_p=v_0$ and $v_{p+1}=v_1$. These identities
count coincident sites twice.

Now $u_2=0$ and $u_3=e_0$. Summing the first recurrence twice
gives, for $0\le k\le r$ and $0\le i<r$,
\[ (u_{k+2})_i=(k-i)_++(k-r+i)_+. \]
Indeed the initial slope contributes $k e_0$ and the remaining
terms are $(k-l)(e_l+e_{-l})$ for $1\le l<k$. Thus the sum of
the entries is $k^2$ and their maximum is $k$. In particular
$u_p=r\one$. The vectors $(v_j)_-$ sum to $2\one$ over one
period. Hence $u_{j+p}-u_j=(2j+r)\one$ for all $j$.
Iteration gives $\sum_i(u_j)_i=\sigma_j$ and
$r\max_i(u_j)_i=\tau_j$ for $j\ge0$.

Placing the weight $-1$ at site zero in layer zero gives the
shifted sequence $u_{j+1}$, since $u_1=-e_0$ and $u_2=0$.
Rotations give all other negative coordinate weights.
For $j\ge2$ the vectors $u_j$ are nonnegative and increase
weakly in every coordinate, since $u_2-u_1=e_0$ and the second
differences are nonnegative. The all-ones weight stays constant.
For the degree at one site in layer $j$, summing over the
rotations in \eqref{eq:degree-weight} gives the two sums
$\sigma_j,\sigma_{j+1}$. For the degree of the entire map we
first maximize over all sites in both layers. The later layer
attains the maximum, and each of the $r$ rotations gives the
same value. This yields $\tau_{2n+1},\tau_{2n+2}$.
Interchanging the initial layers conjugates $F$ to $F^{-1}$.
The expansion follows from $\tau_j=rj(j-2)/p+O_r(1)$.
\end{proof}

\section{Positive orbits and periodicity}\label{sec:positive}

\subsection{A solution with constant exchange ratios}

We first construct a positive solution that will give an upper
bound for all solutions. We seek $u_*\in\R^d$ and $\kappa>0$
such that
\begin{equation}\label{eq:affine-positive}
 \log(\exp(Au_*)+\exp(Bu_*))=2u_*+2\kappa\delta .
\end{equation}

Consider the map $f$ on $\R_{>0}^d$ with components
\[ f_i(z)=\left(\prod_j z_j^{A_{ij}\delta_j}+\prod_j z_j^{B_{ij}\delta_j}\right)^{1/(2\delta_i)}. \]
It preserves order and is homogeneous of degree one since
$A\delta=B\delta=2\delta$. As $z_j\to\infty$ with the other
entries fixed, $f_i(z)\to\infty$ exactly when $(A+B)_{ij}>0$.
The directed graph with these edges $i\to j$ is strongly connected.
By the nonlinear Perron--Frobenius theorem of Gaubert and
Gunawardena \cite[Theorem~2]{GG}, there is a vector $z>0$ with
$f(z)=e^\kappa z$. At a smallest entry $z_i$ we have
$e^\kappa\ge 2^{1/(2\delta_i)}>1$. Taking
$(u_*)_i=\delta_i\log z_i$ gives \eqref{eq:affine-positive}.

With $\log x=\log y=u_*$ the solution is
$\log X_j=u_*+\kappa j(j-1)\delta$. Its ratios are constant
because $C\delta=0$. For any complex initial values $x,y$
with nonzero entries, positivity of the Laurent coefficients
and \eqref{eq:affine-degree} give
\begin{equation}\label{eq:affine-upper}
 \log^+|X_{j,i}(x,y)|\ll (1+j^2)(1+\norm{\log|x|}+\norm{\log|y|}).
\end{equation}
Indeed, in passing from $(e^{u_*},e^{u_*})$ to $(x,y)$ we
multiply the modulus of each Laurent monomial by the exponential
of its weight at $(\log|x|-u_*,\log|y|-u_*)$.

\subsection{An invariant convex function}

We now prove the convergence in Theorem~\ref{thm:growth}.
For one copy with initial point $e^w$, let $u_j$ be the vector
of logarithms in layer $j$, extended by zero on the other color.
By \eqref{eq:affine-log} we have
\[ s_j=\xi^{\mathsf T}u_j,\qquad \rho_j=s_{j+1}-2s_j+s_{j-1}=\sum_{\epsilon_i\not\equiv j\bmod2}\xi_i\varphi((Cu_j)_i). \]
Since $\varphi\ge\log2$, the second differences have a uniform
positive lower bound. In particular $s_j$ is convex in $j$.

The two vectors $Cu_0,Cu_1$ are the restrictions of $z=Cw$ to
colors one and zero, respectively. Together they determine
all the $Cu_j$ and hence all the $\rho_j$ by \eqref{eq:affine-log}.
We therefore regard $\rho_j$ as a function of $z\in E$.
The map $F$ induces a volume-preserving homeomorphism $\mathcal T$
of $E$ given by $\mathcal T(Cw)=C\log F(e^w)$. Indeed,
bipartiteness makes $E$ the direct sum of its two color subspaces.
The first update fixes $Cu_1$ and replaces $Cu_0$ by
\[ Cu_2=-Cu_0+M Cu_1+C\big[\varphi(Cu_1)^{(0)}\big]. \]
For fixed $Cu_1$ this is a point reflection on the other subspace.
The second update has the same form with the colors interchanged.
Thus $\rho_{2k+r}=\rho_r\circ\mathcal T^k$ for $r=0,1$ and $k\in\Z$.

\step{Subsequential limits}
For $n\ne0$ define
\[ P_n(z)=\frac{s_{2n}-s_0-2n(s_1-s_0)}{n^2}. \]
After subtraction of its affine part, the sequence $s_j$ depends
only on its second differences, hence only on $z$. We can choose
$w$ by a fixed linear right inverse of $C$ on $E$. As a function
of $w$, each $\log X_{j,i}$ in this copy is the logarithm of a sum
of exponentials of affine functions,
hence convex. Its gradient is a convex combination of the exponents
and is $O(1+j^2)$ by \eqref{eq:affine-degree}. Since $s_0,s_1$ are
linear, the functions $P_n$ are convex and uniformly Lipschitz.

For $w,v\in\R^d$, positivity and integrality of the Laurent
coefficients give the coordinatewise inequalities
\begin{equation}\label{eq:positive-compare}
 T_{F^n}(w)\le\log F^n(e^w)\le\log F^n(e^v)+T_{F^n}(w-v).
\end{equation}
For the lower bound we keep one monomial of largest weight.
For the upper bound we compare each monomial at $e^w$ with
its value at $e^v$. Together with \eqref{eq:affine-degree}
and \eqref{eq:affine-upper}, this gives local boundedness of
the family $P_n$. Every sequence with $|n|\to\infty$ therefore
has a locally uniformly convergent subsequence. Each limit $P$
satisfies $P(Cw)\ge\tfrac12\psi(w)\gg\norm{Cw}$. Indeed, the
lower bound in \eqref{eq:positive-compare} and the limit in
\eqref{eq:affine-weight} give the first inequality since color zero
contributes $1/2$ to $\xi^{\mathsf T}\delta$. In particular all
sublevel sets of $P$ are compact.

For $w$ in any compact set we have $|s_j|\ll1+j^2$.
Convexity in time then gives $|s_{j+1}-s_j|\ll1+|j|$ by
comparison with secants of length $1+|j|$ on both sides.
Replacing $z$ by $\mathcal Tz$ shifts the sequence by two
before we subtract its affine part. Hence
$P_n(\mathcal Tz)-P_n(z)=O(1/|n|)$ locally uniformly, so
each limit $P$ is invariant under $\mathcal T$.

\step{Uniqueness}
For a bounded measurable $\mathcal T$-invariant set $\Omega\subset E$,
let $I_r=\int_\Omega\rho_r(z)\,dz$ for $r=0,1$, where $dz$ is
Lebesgue measure on $E$. The integral of $\rho_j$ over $\Omega$
depends only on the parity of $j$. Thus
\begin{equation}\label{eq:positive-average}
 \int_\Omega P_n(z)\,dz=(1-1/n)I_0+I_1\qquad(n\in\Z\setminus\{0\}).
\end{equation}
Indeed, after subtracting the affine part and integrating, we
obtain a sequence with initial values zero at times zero and
one and alternating second differences $I_0,I_1$. Its value
at $2n$ is $n(n-1)I_0+n^2I_1$ in either direction.

It follows that any two limits $P,Q$ have equal integrals over
every such $\Omega$. If $P(z)>Q(z)$ at some point $z$, choose
$R>P(z)$ and take $\Omega=\{P>Q\}\cap\{P<R\}$. This is a nonempty
bounded invariant open set on which the two integrals differ.
Thus $P_n$ converges locally uniformly to the same limit $P$
as $n\to\pm\infty$.

\step{From the scalar limit to the coordinates}
Define $\widehat c=2P$ and $c(e^w)=\widehat c(Cw)$. The uniform
positive lower bound on $\rho_j$ gives $c>0$. The definition
of $P_n$ and the bound on consecutive differences yield
\[ \frac{s_j}{j^2}\longrightarrow\frac{c(e^w)}8,\qquad \frac{s_{j+1}-s_j}{j}\longrightarrow\frac{c(e^w)}4 \qquad (|j|\to\infty), \]
locally uniformly in $w$. For the second limit, convexity places
$s_{j+1}-s_j$ between the two secant slopes over
$\lfloor\varepsilon |j|\rfloor$ steps on either side of $j$.
We apply the first limit and let $\varepsilon\downarrow0$.

Since $P$ is invariant with compact sublevel sets, the points
$\mathcal T^n z$ remain in a common compact set for $z$ in a
compact set. Thus $Cu_j$ and the forcing in \eqref{eq:affine-log}
for this copy are bounded. The projection of $u_j$ onto $E$
is bounded as well since $C|_E$ is invertible. On the part of $K$
orthogonal to the two extreme eigenvectors of $M$, the homogeneous
update has period dividing $2h_K$ by \eqref{eq:period-k}.
On this subspace the projection of $u_{j+2h_K}-u_j$ is bounded
since only $2h_K$ successive forcing terms contribute.
By Lemma~\ref{lem:projection}, $u_j$ projects to
$2s_j\delta^{(j)}$ on the two extreme eigenspaces together.
Taking $j=2n+\epsilon_i$ and summing the consecutive differences
over $2h_K$ layers proves both limits in Theorem~\ref{thm:growth}.

\step{The limiting Newton polytopes}
Passing to the limit in \eqref{eq:positive-compare} gives
\begin{equation}\label{eq:recession-bounds}
 \psi(w)\le c(e^w)\le c(e^v)+\psi(w-v).
\end{equation}
Replace $w$ by $v+tw$, divide by $t$ and let $t\to+\infty$.
Homogeneity and continuity of $\psi$ give the recession formula
in Theorem~\ref{thm:degree}. In fact,
\[ \mathcal P=\{\alpha\in\R^d:\sup_w(\langle\alpha,w\rangle-c(e^w))<\infty\}. \]
Indeed, $0\le c(e^w)-\psi(w)\le c(\one)$ and $\psi$ is the
support function of $\mathcal P$.

\subsection{The minimum}

\begin{proposition}\label{prop:affine-min}
Let $u_*,\kappa$ satisfy \eqref{eq:affine-positive}. The minimum
of $c(e^w)$ is $4\kappa$, attained exactly when $Cw=Cu_*$.
More precisely, for $r=\norm{C(w-u_*)}$ we have
\[ \min(r^2,r)\ll c(e^w)-4\kappa\le\psi(w-u_*)\ll r. \]
\end{proposition}

\begin{proof}
Let $\mathcal H(u)=\log(\exp(Au)+\exp(Bu))$ and
$J=\mathcal H'(u_*)$. Each row of $J$ is a strict convex
combination of the corresponding rows of $A,B$. Thus $J$
is irreducible and $J\delta=2\delta$. Choose $\eta>0$
with $\eta^{\mathsf T}J=2\eta^{\mathsf T}$ and
$\eta^{\mathsf T}\delta=1$. By bipartiteness each color
contributes $1/2$ to this scalar product.

Write $v_*=Cu_*$. For each $i$ let $R_i$ measure the error
in the tangent approximation to $\eta_i\varphi$ at $(v_*)_i$,
\[ R_i(t)=\eta_i\big(\varphi(t)-\varphi((v_*)_i)-\varphi'((v_*)_i)(t-(v_*)_i)\big). \]
Since $\varphi''>0$, each $R_i$ is nonnegative and vanishes
only at $(v_*)_i$. In fact $R_i(t)\gg\min(b^2,b)$ for
$b=|t-(v_*)_i|$, by Taylor's formula near the minimum and
convexity elsewhere.

For our chosen copy write $t_j=\eta^{\mathsf T}(u_j-u_*^{(j)})$.
The identity $\mathcal H(u)=Mu+\varphi(Cu)$ and
\eqref{eq:affine-positive} give
\[ t_{j+1}-2t_j+t_{j-1}=\kappa+\sum_{\epsilon_i\not\equiv j\bmod2}R_i((Cu_j)_i). \]
On any bounded measurable invariant set $\Omega\subset E$,
the integrals of the second differences depend only on parity.
As in \eqref{eq:positive-average}, we sum twice, divide by $n^2$
at time $2n$ and use $t_{2n}/n^2\to\widehat c/2$ locally uniformly.
The two parities together give
\[ \int_\Omega(\widehat c(z)-4\kappa)\,dz=2\int_\Omega\sum_i R_i(z_i)\,dz. \]
Taking $\Omega=\{\widehat c<4\kappa\}$ shows that this open set
is empty. The explicit solution gives equality at $v_*$, and
the upper bounds follow from \eqref{eq:recession-bounds}.

For $\varepsilon>0$ the compact convex invariant set
$K_\varepsilon=\{\widehat c\le4\kappa+\varepsilon\}$ contains
a neighborhood of $v_*$. The identity above bounds the mean of
$\sum_iR_i$ on $K_\varepsilon$ by $\varepsilon/2$.
Choose $z_0\in K_\varepsilon$ at maximal distance
$r_\varepsilon=\norm{z_0-v_*}$ from $v_*$. Every point of
$z_0+\tfrac14(K_\varepsilon-z_0)$ is within $r_\varepsilon/2$
of $z_0$, hence at distance at least $r_\varepsilon/2$ from
$v_*$. By convexity this set lies in $K_\varepsilon$ and has
$4^{-\dim E}$ times its volume. The lower bounds for $R_i$
therefore give $\min(r_\varepsilon^2,r_\varepsilon)\ll\varepsilon$.
Since $r\le r_\varepsilon$ whenever $\varepsilon>c(e^w)-4\kappa$,
letting $\varepsilon$ decrease to this value proves the lower bound.
\end{proof}

\begin{example}\label{ex:cycle}
For the cycle of Proposition~\ref{prop:cycle-deg}, $u_*=0$ gives
$\kappa=(\log2)/2$. Since the kernel of the cycle Laplacian consists
of the constant vectors, the minimum is $2\log2$ and occurs
precisely when each initial layer is constant. In fact, for
$z_i(0)=a_0$ and $z_i(1)=a_1$ at every site, the exact solution
is $z_i(j)=a_0^{1-j}a_1^j2^{j(j-1)/2}$.
\end{example}

\subsection{Periodicity of rational functions}\label{sec:upper}

We prove both necessary conditions for a recurrence in
Theorem~\ref{thm:affine-shear}(1). We then prove the periodicity
criterion in part~(2) and deduce Theorem~\ref{thm:upper}.

\step{Necessary conditions}
The forward iterates are regular on a common nonempty open set
precisely when only finitely many primes occur in their reduced
Laurent denominators, up to units. Indeed, such an open set
contains a nonempty $\{P\ne0\}$, so each prime divides $P$.
Conversely, take $P$ to be their product. A common denominator
also requires bounded multiplicities.

Suppose $f\in\C(x)^\times$ satisfies a recurrence of order $m$
at step one. Solving for $f_{n+m}$ shows that all forward poles
come from $f_0,\ldots,f_{m-1}$ and the coefficients of the monic
recurrence. Fix $w$. Solving for either end bounds its weight by
the largest weight of the other iterates plus a constant independent
of $n$. Hence $\max_{0\le j<m}h_{f_{n+j}}(w)$ changes by a bounded
amount in one step and is $O(1+|n|)$. Dividing by $n^2$ and
using \eqref{eq:pullback} gives $h_f(\delta)\psi(w)=0$.
Since $\psi(e_i)>0$, we have $h_f(\delta)=0$.

For $t\in\C^\times$ the difference $f(t^\delta x)-f(x)$ also
satisfies a recurrence. Indeed, $F$ commutes with this scaling,
so the product of the two recurrence polynomials annihilates
the difference. Since $h_f(\delta)=0$, the leading forms at
$\delta$ cancel. A nonzero difference would have negative
weight at $\delta$, which we just excluded. Thus $f$ has degree
zero. A periodic $f$ satisfies a recurrence and its finitely
many iterates have a common Laurent denominator.

\step{Translations of Newton polytopes}
Translation preserves every width. To detect a translation along
a subsequence we compare widths one step before and one step
after each term.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:width}
Let $f\in\C(x)^\times$ and suppose the $f_n$, $n\in\Z$, have
a common Laurent denominator $Q$. If for some integer $N\ge1$
and $\alpha\in\R^d$ we have
\[ h_{f_{Nk}}(w)=k\langle\alpha,w\rangle+O_w(1)\qquad(k\in\Z,\ w\in\R^d), \]
then $\alpha=0$.
\end{lemma}

\begin{proof}
For $s=\pm1$ the width of $Qf_{Nk+s}$ in direction $w$ is
nonnegative. By \eqref{eq:pullback} it equals
\[ k\langle\alpha,T_{F^s}(w)+T_{F^s}(-w)\rangle+O_w(1). \]
Both signs of $k$ occur, so the coefficient of $k$ vanishes.
If $w$ is supported on color zero, the first update negates $w$
and the second gives $T_F(w)=-w-Mw+|Cw|/2$. Hence
$T_F(w)+T_F(-w)=|Cw|$. For color one the same identity holds
with $F^{-1}$.
The two color parts of $w$ have images under $C$ with disjoint
supports, so
\[ \langle\alpha,|Cw|\rangle=0\qquad(w\in\R^d). \]

We next show that $\langle\alpha,z\rangle=0$ whenever $z$ is
supported on one color and satisfies $Mz=0$ and $C|Cz|=0$.
Compare the tropical solutions from $z$ and $-z$. Their initial
layers of ratio weights are $0$ and $\pm Cz$ in some order.
Since $MCz=CMz=0$ and $C|Cz|=0$, the tropical form of
\eqref{eq:affine-log} gives $v_{j+2}=-v_j$ in both solutions.
Thus the forcing terms $|v_j|/2$ agree. The difference of the
original weights evolves by the homogeneous recurrence from $0$
and $2z$ in the same order. As $Mz=0$,
\[ T_{F^n}(z)-T_{F^n}(-z)=2(-1)^n z . \]
Now $h_f$ is Lipschitz, being a difference of maxima of finitely
many linear forms. By \eqref{eq:pullback} the difference
$h_{f_{Nk}}(z)-h_{f_{Nk}}(-z)$ is bounded. By hypothesis it is
$2k\langle\alpha,z\rangle+O(1)$, proving the claim.

To combine these two observations, fix $i$ and let $J$ consist
of the indices $j$ with $C_j$ proportional to $C_i$. Write
$a$ for the restriction of $\alpha$ to $J$, extended by zero.
Choose $u\in\ker C_i$ with $C_j u\ne0$ for $j\notin J$,
avoiding finitely many proper subspaces. For each $w$ and all
sufficiently small $t>0$ the terms outside $J$ cancel in
\[ 0=\langle\alpha,|C(u+tw)|+|C(u-tw)|-2|Cu|\rangle=2t\langle a,|Cw|\rangle. \]
Taking $w=e_j$ gives $M^{\mathsf T}a=0$ since $|Ce_j|=2Me_j$.
Hence $z=D^{-1}a$ satisfies $Mz=0$. It is supported on one color
because the rows indexed by $J$ are proportional. By
symmetrizability the corresponding columns are also proportional,
so $Cz=\lambda Ce_i$ for some $\lambda\in\R$. Since
$\lambda MC e_i=MCz=0$, we have $C|Cz|=2|\lambda|CM e_i=0$.
Our claim gives $0=\langle\alpha,z\rangle=a^{\mathsf T}D^{-1}a$.
Since $D$ is positive diagonal, $a=0$. This holds for every $i$.
\end{proof}

\step{Scalings}
For $w\in K\cap\Z^d$ write $(t^w x)_i=t^{w_i}x_i$ and denote
the leading form of $f\in\C(x)^\times$ at $w$ by
$\operatorname{in}_w f$. Thus the leading term of $f(t^w x)$
at $t=\infty$ is $t^{h_f(w)}\operatorname{in}_w f(x)$.
We call $f$ \emph{homogeneous in direction $w$} if
$f(t^w x)=t^{h_f(w)}f(x)$, and \emph{$K$-homogeneous} if this
holds for all $w\in K\cap\Z^d$.

To check $K$-homogeneity it suffices to use a basis of $K$
consisting of integral vectors. Indeed, if $f$ is homogeneous
in these directions, each scaling preserves the reduced Laurent
numerator and denominator up to units. These units are scalars
since the supports are unchanged.
Thus all monomials in the numerator have the same weight on $K$,
and likewise for the denominator. The difference of the two
linear forms is the \emph{$K$-weight} $\chi$ of $f$. In particular,
\[ h_f(w+u)=h_f(w)+\chi(u)\qquad(w\in\R^d,\ u\in K). \]

A color update replaces $w_i$ by $(Aw)_i-w_i$ on that color
and fixes the other entries. This is an involution of $K$,
since $K$ is stable under $A$ and restriction to either color.
On $K$ it agrees with the tropical update. Thus $S=T_F|_K$
is a linear automorphism preserving $K\cap\Z^d$, and for
$w\in K\cap\Z^d$ we have
\[ F^n(t^w x)=t^{S^n w}F^n(x)\qquad(n\in\Z). \]
If $h_K\mid N$, then $S^N w-w\in\R\delta$ for all $w\in K$.
Indeed, the nonextreme modes return after $2N$ layers by
\eqref{eq:period-k}. On the extreme modes the coefficients of
the initial layers $a\delta^{(0)},b\delta^{(1)}$ evolve with
zero second difference, so both change by $2N(b-a)$.
In particular, $\chi\circ S^N=\chi$ whenever $\chi(\delta)=0$.

\begin{proof}[Proof of Theorem~\ref{thm:affine-shear}(2)]
It remains to prove sufficiency. Suppose $f$ has degree zero
and the $f_n$, $n\in\Z$, have a common Laurent denominator $Q$.

\step{The $K$-homogeneous case}
Suppose $f$ has $K$-weight $\chi$.
By Proposition~\ref{prop:bounded-ratios} we can choose a positive
multiple $N$ of $h_K$ such that $2N$ is a period of the tropical
exchange ratios for all $2d$ initial weights $w=\pm e_i$.
Write $\sigma=F^N$ and $g_k=f_{Nk}$. Since $\chi(\delta)=0$,
each $g_k$ has weight $\chi\circ S^{Nk}=\chi$.

For $w=\pm e_i$ we have $CT_\sigma(w)=Cw$. Since
$T_\sigma(w)-w\in K$, the weight formula above and
\eqref{eq:pullback} give
\[ h_{g_{k+1}}(w)-h_{g_k}(w)=\chi(T_\sigma(w)-w). \]
The increment is independent of $k$. Thus the largest and
smallest exponents of $x_i$ in $Qg_k$ are affine in $k$.
Their difference is nonnegative for all $k\in\Z$, so they
have the same integer slope $\alpha_i$. Hence the supports of
$x^{-k\alpha}Qg_k$ lie in a fixed box. In particular,
$h_{g_k}(w)=k\langle\alpha,w\rangle+O_w(1)$ for every $w$.
Lemma~\ref{lem:width} gives $\alpha=0$.

It follows that the $g_k$ span a finite-dimensional complex
vector space $V$ stable under pullback by $\sigma$. We claim
that this pullback is diagonalizable. Otherwise a Jordan chain
gives $a,b\in V$ and $\lambda\ne0$ with
\[ a\circ\sigma=\lambda(a+b),\qquad b\circ\sigma=\lambda b,\qquad b\ne0 . \]
The quotient $R=a/b$ satisfies $R\circ\sigma=R+1$.
Since $a,b$ have the same $K$-weight, $R$ is invariant under
$K$-scalings. The integral vectors in $K$ span $K$ since $C$
is integral. Thus positive $K$-scalings act transitively on
each fiber of $x\mapsto C\log x$.

The regular locus of $R$ on the positive torus is therefore
a union of fibers, and $R$ descends to a continuous function
on a nonempty open subset of $E$. Choose a ball with closure
in this subset on which $\operatorname{Re}R$ varies by less
than one. Its forward images under $\mathcal T^N$ have equal
positive volume and lie in one compact sublevel set of
$\widehat c$. Two images must overlap, so some point of the
ball returns to it after $j>0$ steps. This contradicts
$R\circ\sigma^j=R+j$, since $R$ is regular on both fibers.
Thus the pullback is diagonalizable. Its eigenvalues are roots
of unity by the argument following \eqref{eq:pullback}, so
some power fixes $V$ pointwise.

\Needspace{10\baselineskip}
\step{Reduction by leading forms}
We first choose a positive multiple $H$ of $h_K$ such that
$F^H$ fixes all periodic rational functions. In $\C[x,y]$
consider the ideal generated by the differences
$P(x)R(y)-P(y)R(x)$ for all periodic $P/R$ with $P,R$
polynomials. Finitely many of these differences generate the
ideal. Choose $H$ divisible by the periods of the corresponding
functions. Substituting $y=F^H(x)$ then annihilates the ideal.

Taking a leading form in any integral direction $w\in K$
preserves the common denominator property. Indeed, for
$w_n=S^{-n}w$ we have $f_n(t^{w_n}x)=f(t^w F^n(x))$.
Comparing leading coefficients at $t=\infty$ gives
\[ (\operatorname{in}_w f)\circ F^n=\operatorname{in}_{w_n} f_n=\frac{\operatorname{in}_{w_n}(Qf_n)}{\operatorname{in}_{w_n}Q}. \]
Only finitely many leading forms of $Q$ occur, so their product
is a common Laurent denominator for these iterates.

Choose a basis $w_1=\delta,w_2,\ldots,w_r$ of $K$ consisting
of integral vectors. We prove by descending induction on $j$
that $F^H$ fixes every $f$ satisfying our hypotheses and
homogeneous in directions $w_1,\ldots,w_j$. We have proved
this for $j=r$. Suppose $1\le j<r$ and let $w=w_{j+1}$.
Since the scalings commute, $\operatorname{in}_w f$ has the
same weights as $f$ in the first $j$ directions. It is also
homogeneous in direction $w$, so $F^H$ fixes it by induction.

Suppose $g=f\circ F^H-f\ne0$. Since $S^H w-w\in\R\delta$
and $f$ has degree zero, \eqref{eq:pullback} gives
\[ h_g(w)\le h_{f\circ F^H}(w)=h_f(w). \]
Among all such $f$ giving this same $g$, choose one minimizing
the integer $h_f(w)$. Replacing $f$ by $f-\operatorname{in}_w f$
leaves $g$ unchanged and preserves homogeneity in the first $j$
directions. The product of the two common denominators works
for the difference. But cancellation of the leading form
strictly lowers $h_f(w)$, a contradiction. This proves the
induction step, and $j=1$ gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Since $(C^{\mathsf T}\Sigma)^{\mathsf T}\delta=\Sigma C\delta=0$,
every cluster variable is homogeneous for the $\delta$-grading
\cite[Proposition~3.2]{Grabowski}. For $f\in\mathcal U$ the
homogeneous components are the coefficients of $f(t^\delta x)$
as a Laurent polynomial in $t$. They belong to every cluster
Laurent ring and hence to $\mathcal U$.

Since $F$ preserves $\mathcal U$, every iterate $f_n$ of
$0\ne f\in\mathcal U$ is Laurent. Its width
$h_{f_n}(w)+h_{f_n}(-w)$ is nonnegative. Taking $w=e_i$ in
\eqref{eq:pullback} gives $p_f\ge0$ since $\psi(\pm e_i)>0$.
Applied to each homogeneous component, this proves nonnegativity
of the grading. Uniform convergence on the unit sphere gives
the asserted limit of Newton polytopes.

Theorem~\ref{thm:affine-shear}(2) with $Q=1$ gives periodicity
in degree zero. A periodic function satisfies a recurrence, and
we have seen that every function satisfying a recurrence has
degree zero.
\end{proof}

\section{Exchange divisors and rational conserved quantities}\label{sec:returns}

We prove the equivalence of (1)--(4) in Theorem~\ref{thm:affine-conserved}.
The key is to follow a prime divisor through successive changes
of cluster. If two opposite rows share an exchange factor, this
factor makes a positive contribution to a second difference
of weighted orders. We show that the contribution recurs
periodically, so the multiplicity grows quadratically.
If there are no opposite rows, every iterated coordinate is
squarefree.

We work with one copy. Write $X_{j,i}=X_i(j)$ when
$\epsilon_i\equiv j\bmod2$ and extend vectors of orders by zero
on the other color. Write $E_i(y)=y^{A_i}+y^{B_i}$ for the
exchange polynomial at $i$. We write $\ord_P$ for the order
along a prime divisor $P$ in a torus chart, counting poles
negatively. We also use $P$ for an irreducible Laurent polynomial
defining the divisor.

\subsection{Products of exchange polynomials}\label{sec:rows}

We partition the indices into \emph{row classes} $J$ by
equality of the rows $C_i$ up to sign. For $\alpha\in\Z^d$ we have
\begin{equation}\label{eq:row-test}
 \prod_i(y^{A_i}+y^{B_i})^{\alpha_i}\text{ is a monomial}
 \quad\Longleftrightarrow\quad
 \sum_{i\in J}\alpha_i=0\text{ for every }J .
\end{equation}
The reverse implication follows from disjointness of the supports
of $A,B$, since the exchange polynomials within each class then
coincide. Conversely choose an integral vector $w$ so that
$m_J=|C_j w|$, $j\in J$, are positive and pairwise distinct.
It suffices to avoid finitely many proper hyperplanes.
Substituting $y=t^w$ gives, up to a power of $t$,
$\prod_J(1+t^{m_J})^{\sum_{i\in J}\alpha_i}$. The power series
at zero has constant term one. If some exponent is nonzero, the
smallest corresponding $m_J$ gives another nonzero coefficient,
contradicting the monomial hypothesis.

Consequently $(y^A+y^B)^C=\one$ if and only if $C\one_J=0$ for
every class $J$. Since $DC=C^{\mathsf T}D$, this means that
within each class the sums of $D_{ii}$ over the two signs agree.
For symmetric matrices this is exactly the condition that all
rows can be paired with their negatives. By \eqref{eq:affine-ratio}
the identity is equivalent to $Y_{j+2}=Y_j^{-1}$, or, on a
single copy, to $(F(x))^C=x^{-C}$.

\subsection{Mixed exchange factors}

For an irreducible Laurent factor $P$ over $\Q$ of some $E_i(x)$
let $I(P)$ be the set of indices $i$ with $P\mid E_i(x)$,
called \emph{$P$-partners} in \cite[Definition~2.6]{GLS}.
By \cite[Lemma~2.1 and Proposition~2.3]{GLS}, up to a unit $P$
is a cyclotomic polynomial in a primitive character $x^\gamma$.
For $i\in I(P)$ we have $C_i=m_i\gamma^{\mathsf T}$, where the
nonzero integers $m_i$ have the same $2$-adic valuation.
For the common-factor criterion see also \cite[Lemma~3.1]{BFZ}.
We call $P$ \emph{mixed} if both signs occur among the $m_i$.
All indices in $I(P)$ have the same color. Passing to a complex
irreducible factor of $P$ leaves $I(P)$ unchanged by Galois
conjugacy.

\begin{proposition}\label{prop:affine-return}
There is a finite set $\mathcal S$ of irreducible Laurent factors
over $\Q$, up to associates, containing every mixed factor.
For each $P\in\mathcal S$ there is a constant $\beta_P>0$ such
that at every vertex, in both time directions,
\[ \ord_P (F^n)_i=4\beta_P\delta_i n^2+O_P(1+|n|). \]
Every other irreducible Laurent factor has multiplicity at most
one in each coordinate. If there are no mixed factors, then
$\mathcal S$ is empty and every iterated coordinate is squarefree.
\end{proposition}

\step{The row criterion}
We claim that mixed factors exist exactly when two rows of $C$
are opposite. Opposite rows share all their exchange factors,
each of which is mixed. Conversely suppose $P$ is mixed and
choose rows $m\gamma^{\mathsf T},-n\gamma^{\mathsf T}$ with
$m,n>0$. Since $A^2\delta=B^2\delta=4\delta$, we have
$(A^2)_{ii},(B^2)_{ii}\le4$. Every positive entry has a positive
reverse entry, so all entries are at most four. Thus
$m,n\in\{1,2,3,4\}$. Their $2$-adic valuations agree, so
either $m=n$ or $\{m,n\}=\{1,3\}$.

In the latter case write $C_i=-3C_j$. Then $A_i=3B_j$ and
$B_i=3A_j$. The diagonal bounds force each of $A_i,B_i$ to
have a single nonzero entry equal to three.
Write $A_i=3e_r^{\mathsf T}$ and $B_i=3e_s^{\mathsf T}$. Taking
rows $i,j$ in $AB=BA$ gives $B_r=A_s$ and $B_s=A_r$, hence
$C_r=-C_s$. Thus whenever a mixed factor exists we can choose a
vertex $i_*$ at which every exchange factor is mixed.

\subsection{The quotient torus}\label{sec:quot-torus}

Consider the torus $T=\operatorname{Spec}\Q[\Lambda]$ with
character lattice $\Lambda=K^\perp\cap\Z^d$, where we use the
ordinary pairing. This lattice is the saturation of the row
lattice of $C$, so it contains the primitive exponent $\gamma$
of every exchange factor. For a related reduction of cluster maps
from periodic quivers see \cite[Theorem~2.6 and Lemma~2.9]{FH}.
In suitable monomial coordinates the map from the original torus
to $T$ is a projection. In particular every irreducible element
of $\Q[\Lambda]$ stays irreducible in the original Laurent ring.

The color updates act by involutions on the scaling weights
in $K$ (Section~\ref{sec:upper}). Thus each update descends to
a birational involution of $T$. It fixes each character of the
unchanged color and sends each character of the updated color
to its inverse times a rational function of the unchanged color.
Since $\Lambda$ splits by color, the logarithmic Jacobian is
$\pm1$.

Every iterated coordinate is homogeneous for these scalings.
So is each irreducible Laurent factor, since widths are
nonnegative and additive under multiplication.
Hence each factor is, up to a monomial, the pullback of a
prime on $T$. On the full torus we represent a prime over $\Q$
by a primitive polynomial in $\Z[x]$ with minimum exponent zero
in every variable. A factor of an iterated coordinate has no
zeros on the positive real torus, so we choose its sign to make
it positive there.

\subsection{Returns of prime divisors}\label{sec:prime-charts}

At time $t$, write $(x,y)$ for the chart consisting of layers
$t,t+1$, with $x$ about to change. A prime divisor of $T$
defines an order on its function field. We say that it
\emph{returns} in a new chart if every character of $T$ in
that chart has order zero. After lifting the divisor to the
full torus, this means that the vector of orders of the
coordinates belongs to $K$, since the characters of $T$ have
exponent lattice $\Lambda$.

At a return the characters are units at the generic point of
the divisor, so the change of charts on $T$ is regular there.
Its logarithmic Jacobian is $\pm1$, hence the map is \'etale
there and the image of the divisor has codimension one.
The two local rings are discrete valuation rings in the same
field and one dominates the other. They therefore coincide.
In particular the order at a return is again the normalized
order of a prime in the new chart.

We also use a fact about residues on the full torus
\cite[Proposition~2.7 and its proof]{Entropy}.
Fix a complex prime divisor of the initial chart. In any later
or earlier chart, the exponents of characters with constant
nonzero residue along this divisor span at most a line.
Each nontrivial such character differs from its residue by
a function of order one.

Indeed, let $\pi$ be a local equation of the divisor and choose
a basis of regular differentials at its generic point beginning
with $d\pi$. Replace $d\pi$ by $d\pi/\pi$. In the new basis
$d\log R$ has regular coefficients for every nonzero rational
function $R$, as one sees by writing $R$ as a power of $\pi$
times a unit. If $\ord_\pi(R-c)=k>0$ for $c\in\C^\times$,
all these coefficients have order at least $k$.
Complete any independent character exponents to a rational
basis using integral vectors. The wedge of the corresponding
logarithmic differentials is a nonzero constant times the
original volume form, which has order exactly one in the new
basis. Thus at most one of these characters has constant
nonzero residue, and then $k=1$.

\begin{lemma}\label{lem:return-step}
Lift a prime of $T$ to the full chart $(x,y)$, where its orders
on all entries of $x,y$ are zero. Write the next three updates as
\[ x'_i=E_i(y)/x_i,\qquad y'_k=E_k(x')/y_k,\qquad x''_i=E_i(y')/x'_i . \]
If the prime divides no $E_i(y)$, the first return takes one
update, with zero orders. Otherwise denote the prime by $P$,
set $s=\one_{I(P)}$ and choose the sign of $\gamma$ so that
$\lambda=\sum_{i\in I(P)}D_{ii}m_i\ge0$. Then
$Cs=\lambda D^{-1}\gamma$.
If $\lambda=0$, the first return takes one update and the
orders of $x'$ are $s$. If $\lambda>0$, the first return takes
three updates. The orders of $x',y',x''$ are $s,v,Mv$, where
$v=\min(As,Bs)\in K$ and the minimum is taken coordinatewise.
In this last case $v\ne0$ exactly when $P$ is mixed.
\end{lemma}

\begin{proof}
The formula for $Cs$ follows from $DC=C^{\mathsf T}D$.
Since the exchange binomials are squarefree, the orders of
$x'$ are zero if the prime divides none of them and $s$
otherwise. This proves both assertions about a single update.

Suppose $\lambda>0$. Multiply the entries $s_i$ with $m_i>0$
by a common factor in $[0,1)$ so that the resulting vector
$\tilde s$ satisfies $\sum_{i\in I(P)} D_{ii}m_i\tilde s_i=0$.
Thus $C\tilde s=0$. For $\gamma_k>0$ this change decreases
only $(As)_k$, the larger of the two entries. For $\gamma_k<0$
it decreases only $(Bs)_k$, and for $\gamma_k=0$ it changes
neither. Hence $v=A\tilde s=B\tilde s\in K$.
Since $A$ has no zero column, $v\ne0$ exactly when $\tilde s\ne0$,
that is, when some $m_i$ is negative.

Work at any complex factor $y^\gamma-\zeta$ of $P$. All such
factors give the same orders on rational functions over $\Q$.
In the chart $(x',y)$ the character $y^\gamma$ has residue
$\zeta$. If the two terms of $E_k(x')$ have equal order,
their ratio $(x')^{C_k}$ has order zero. Its exponent is
independent of that of $y^\gamma$, since the characters use
different colors. Its residue therefore cannot be $-1$.
Thus there is no cancellation and the orders of $y'$ are $v$.

For $\gamma_k>0$ the term of lower order in $E_k(x')$ is
$(x')^{B_k}$, and for $\gamma_k<0$ it is $(x')^{A_k}$.
Taking row $i$ with $m_i>0$ in $AB=BA$ gives
$\gamma_+^{\mathsf T}B=\gamma_-^{\mathsf T}A$.
Thus the monomials of lower order cancel in the product
$(y')^\gamma=y^{-\gamma}\prod_{\gamma_k\ne0}(1+H_k)^{\gamma_k}$,
where $H_k$ is the ratio of the term of higher order to the
term of lower order. In particular $(y')^\gamma$ has residue
$\zeta^{-1}$. Applying the residue argument in the chart
$(x',y')$ shows that cancellation in $E_i(y')$ requires
$C_i$ to be parallel to $\gamma^{\mathsf T}$. For each such row
write $C_i=m_i\gamma^{\mathsf T}$, extending the notation beyond
$I(P)$. The binomial $1+(y')^{C_i}$ vanishes precisely when
$\zeta^{m_i}=-1$, and then to order one. Its order is therefore
$s_i$. Since $Cv=0$, the orders of the exchange polynomials
are $Mv+s$. Division by $x'_i$ leaves the orders $Mv$ for $x''$.

Both intermediate charts contain $x'$ with $Cs\ne0$.
In the last chart both order vectors lie in $K$, so this is
the first return.
\end{proof}

By Lemma~\ref{lem:return-step}, first return permutes the
pairs $(\epsilon,P)$ consisting of the parity of the first
layer and a prime of $T$. Indeed, applying the same rule
backwards gives the inverse, since there is no intermediate
return in either direction. Each return advances time by one
or three updates, so the parity always changes.

\step{A recurrence for the orders}
Fix a prime $P$ of $T$ at time zero. Write $u_j$ for the
vector of orders of layer $j$ along the lift of $P$ to the
full initial torus. At a return time $t$ we have
$u_t,u_{t+1}\in K$. Let $b_j\in K$ solve
$b_{j+1}+b_{j-1}=Mb_j$ with $b_t=u_t$ and $b_{t+1}=u_{t+1}$.

Up to the next return we add to $b_j$ the orders computed in
Lemma~\ref{lem:return-step} from zero initial orders. To see this,
divide each new cluster variable by a monomial in the return
chart with the same weights under all scalings from $K$.
Such a monomial exists by homogeneity, for instance any term
in the Laurent expansion. Its order for the weights $u_t,u_{t+1}$
is the corresponding entry of $b_j$, since $A=B=M$ on $K$.
The quotient descends to $T$, where its order is the one
computed in the lemma.

Combining these calculations gives a single recurrence in both
time directions. At each return time $t$, define a correction
$\chi_j$ and a forcing term $\omega_j$ as follows, with all unspecified
entries zero.
\[
\begin{array}{lccc}
\toprule
\text{Exchange factor at }t&\text{Next return}&\text{Correction}&\text{Forcing}\\
\midrule
\text{None}&t+1&0&0\\
Cs=0&t+1&0&\omega_{t+1}=s\\
Cs\ne0&t+3&\chi_{t+2}=s&\omega_{t+2}=v\\
\bottomrule
\end{array}
\]
Then $w_j=u_j-\chi_j$ belongs to $K$ and
\begin{equation}\label{eq:prime-rec}
 w_{j+1}+w_{j-1}=Mw_j+\omega_j,\qquad w_0=w_1=0 .
\end{equation}
Indeed for a return after three updates the differences
$w_j-b_j$ at $j=t+2,t+3,t+4$ are $0,v,Mv$, respectively.
The zero initial conditions hold because time zero is itself
a return. Both sequences $(\omega_j)$ and $(\chi_j)$ take only
finitely many values. The forcing is nonnegative, and its
nonzero terms correspond precisely to mixed factors at the
exchanges. In particular $Cu_j=C\chi_j$ is bounded, as is
$u_{j+1}+u_{j-1}-Mu_j$.

\subsection{Finiteness of the orbits of mixed factors}

We need an additive height for which bounded height leaves
only finitely many factors up to monomials. We use evaluations
at positive integers. For $P\in\Z[x^{\pm1}]$ positive on the
positive torus, shift its minimum exponent in each variable to
zero and call the resulting polynomial $\bar P$. Let
$d_k(P)=\deg_{x_k}\bar P$ be the width in direction $e_k$.
Choose independent random integers $a_k$ with
$\Pr(a_k=n)=2^{-n}$ for $n\ge1$ and write $a=(a_1,\ldots,a_d)$.
Define
\[ \Phi(P)=\sum_k d_k(P)+\mathbb E\log\bar P(a). \]
The expectation is finite since $\log\bar P(a)\ll_P 1+\log\|a\|$.
The height is additive, and both terms are nonnegative since
$\bar P(a)$ is a positive integer. If $\Phi(P)\le b$, each degree
is at most $b$, and the value at each point of the grid
$\{1,\ldots,\lfloor b\rfloor+1\}^d$ is bounded in terms of
$b,d$, since that point has fixed positive probability.
Interpolation on the grid proves the required finiteness.

For the vector $r_j=(\Phi(X_{j,i}))_i$ on layer $j$, extended
by zero, we have
\begin{equation}\label{eq:additive}
 r_{j+1}+r_{j-1}=Mr_j+O(1),\qquad \|r_j\|\ll 1+j^2 .
\end{equation}
Indeed, writing $X=X_{j,i}$, we have
\[ \Phi(X)=\mathbb E\log X(a)+\sum_k\bigl(d_k(X)+h_X(-e_k)\,\mathbb E\log a_k\bigr). \]
By \eqref{eq:recession-bounds} and $\psi(w)\asymp\norm{Cw}$,
\[ \norm{C\log F^n(a)}\ll c(F^n(a))=c(a)\ll1+\log\norm a . \]
Thus the forcing in \eqref{eq:affine-log} has uniformly bounded
expectation. The remaining terms are linear combinations of the
weights at $\pm e_k$, whose forcing is uniformly bounded by
Proposition~\ref{prop:bounded-ratios}. This proves the recurrence
in \eqref{eq:additive}, and Lemma~\ref{lem:projection} gives the
growth bound.

\begin{proof}[Proof of Proposition~\ref{prop:affine-return}]

For a mixed factor $P_*$ let $\epsilon_*$ be the common color
of the indices in $I(P_*)$. Suppose the pair $(\epsilon_*,P_*)$
has infinite orbit under the first return permutation. Its
predecessors are all distinct. Among the first $\lfloor N/6\rfloor$
predecessors at least $c_0N$ have parity zero for large $N$,
where $c_0>0$ is absolute. Indeed the parity alternates.
From each of these pairs $(0,P)$ we reach $(\epsilon_*,P_*)$
in at most $N/2$ updates since each return takes at most three.
Lifting to the full initial torus gives distinct primes $P$.

For each such prime let $L_j=\xi^{\mathsf T}w_j$. By
\eqref{eq:prime-rec} we have $L_0=L_1=0$ and
$L_{j+1}-2L_j+L_{j-1}=\xi^{\mathsf T}\omega_j\ge0$.
The exchange involving $P_*$ contributes a fixed positive term
at some $j$ between $1$ and $N/2+2$. Its weight in
$L_N=\sum_{j=1}^{N-1}(N-j)\xi^{\mathsf T}\omega_j$ is at least
$N/2-2$. Consequently
\[ \sum_{\epsilon_i\equiv N\,(2)}\xi_i\ord_P X_{N,i} = \xi^{\mathsf T}u_N \ge L_N\ge c_1N \]
for a constant $c_1>0$ independent of $P$ and $N$.

Each of these primes divides an iterated coordinate, so with
our normalization it is positive on the positive torus. Multiply
each inequality by $\Phi(P)$ and sum. By additivity and \eqref{eq:additive},
\[ c_1N\sum_P\Phi(P)\le \sum_{\epsilon_i\equiv N\,(2)}\xi_i\Phi(X_{N,i})\ll N^2 . \]
Since we have at least $c_0N$ primes, their mean height is
bounded independently of $N$. At least half have height at most
twice this bound, contradicting finiteness at bounded height.

Let $\mathcal S$ consist of the primes $P$ for which $(0,P)$
belongs to the return orbit of some pair $(\epsilon_*,P_*)$
as above. There are only finitely many mixed factors, so
$\mathcal S$ is finite. For $P\in\mathcal S$, the sequences
$(\omega_j)$ and $(\chi_j)$ are periodic, with a period given by the
total number of updates around the orbit. At least one forcing
term per period is nonzero. Applying Lemma~\ref{lem:projection}
to \eqref{eq:prime-rec} and restoring the bounded correction gives
\[ \ord_P X_{j,i}=\delta_i\beta_P j^2+O_P(1+|j|), \qquad \beta_P=\operatorname{mean}_j(\xi^{\mathsf T}\omega_j)>0 . \]

If $P\notin\mathcal S$, all $\omega_j$ vanish. Hence $u_j=\chi_j$
for every $j$. Such a prime can occur only with multiplicity
one, and only at a vertex whose exchange has an unmixed factor.
A prime that does not descend to $T$ cannot occur at all,
by homogeneity. When there are no mixed factors this proves
squarefreeness over $\Q$, hence also over $\C$ in characteristic
zero.

Every mixed factor at a vertex of color zero belongs to
$\mathcal S$ by construction. For a mixed factor at a vertex
of color one, apply Lemma~\ref{lem:return-step} backwards from
the initial chart. At the first backward return one layer has
nonzero order vector in $K$, either $s$ if $Cs=0$ or $v$ if
$Cs\ne0$. This is impossible outside $\mathcal S$, since
$\chi_j$ vanishes on both layers of every returning chart.
Finally $j=2n+\epsilon_i$ gives the asserted coefficient
$4\beta_P\delta_i$.
\end{proof}

\subsection{Periodicity of the ratios}

Assume (1) and choose a vertex $i_*$ at which every exchange
factor is mixed. Write
\[ X_{j,i}=x^{a_{j,i}}\prod_{P\in\mathcal S}P(x)^{u_{j,i}(P)} R_{j,i}(x), \]
where $a_{j,i}$ is the vector of minimum exponents,
$u_{j,i}(P)=\ord_P X_{j,i}$, and $R_{j,i}\in\Z[x]$ has minimum
exponent zero in each variable. By our sign convention $R_{j,i}$
is positive on $\R_{>0}^d$. Whenever $i_*$ occurs in the layer
we have $R_{j,i_*}=1$, since the iterates are primitive and no
prime outside $\mathcal S$ occurs at $i_*$.

Let $r'_j$ be the vector of heights $\Phi(R_{j,i})$ on layer
$j$, extended by zero. Applying $\Phi$ to the factorization
gives $r'_{j+1}+r'_{j-1}=Mr'_j+O(1)$ by \eqref{eq:additive}
and the bounded errors in the order recurrences for the
finitely many $P\in\mathcal S$. The left side vanishes at
$i_*$, so $(Mr'_j)_{i_*}$ is bounded. All summands are
nonnegative, so each neighbor of $i_*$ has bounded height.
Repeating the argument along paths gives a uniform bound at
every vertex. Hence only finitely many $R_{j,i}$ occur, proving
$(1)\Rightarrow(3)$.

\step{From factors to ratios and back}
By Galois conjugacy, (3) is equivalent to the same assertion
over $\Q$. Suppose (3) holds. Each ratio $(F^n(x))^{C_i}$ is
a product of powers of a fixed finite set of primes and of
the original variables. All these exponents are bounded.
For the primes this follows from $Cu_j=C\chi_j$. For the
variables it follows from Proposition~\ref{prop:bounded-ratios}
applied to the weights $-e_k$, which give the negatives of
the minimum exponents. Since each row of $C$ uses just one
color, we apply the bounds to the two layers separately.
Primitivity and positivity fix the scalar factor. Thus the
ratios have finite orbits and are periodic by invertibility.
This proves $(3)\Rightarrow(2)$.

Conversely assume (2). Only finitely many functions
$1+X_j^{C_i}$ occur in the exchanges. Indeed the first color
uses the ratios of the current tuple and the second uses
those of the next tuple. Take the union of the prime factors
of their numerators and denominators. The recurrence
$X_{j+1,i}=X_j^{B_i}(1+X_j^{C_i})/X_{j-1,i}$
introduces no new Laurent primes in either time direction.
This proves $(2)\Rightarrow(3)$. Finally, if (1) fails, then
(3) and squarefreeness would bound all widths, contradicting
the Newton polytope limit in Theorem~\ref{thm:degree}.
Thus $(3)\Rightarrow(1)$.

\subsection{Rational time-dependent conserved quantities}

Assume (2). Choose $\eta\in\Z^d$ positively proportional to
$\xi$, and let $e$ be the least common period
of the exchange ratios. Define
\[ V=\frac{\prod_{\epsilon_i=1}x_i^{\eta_i}}{\prod_{\epsilon_i=0}x_i^{\eta_i}},\qquad g=\frac{V\circ F^e}{V},\qquad f=\prod_{k=0}^{e-1}(V\circ F^k). \]
For positive initial data let
$s_j=\sum_{\epsilon_i\equiv j\,(2)}\eta_i\log X_{j,i}$.
Since $B^{\mathsf T}\eta=2\eta$, the second difference
$s_{j+1}-2s_j+s_{j-1}$ is the sum of
$\eta_i\log(1+X_j^{C_i})$ over the vertices being updated.
Adding the differences at $j=1,2$ and exponentiating gives
\[ \frac{V\circ F}{V}=\prod_{\epsilon_i=0}(1+x^{C_i})^{\eta_i}\prod_{\epsilon_i=1}(1+F(x)^{C_i})^{\eta_i}. \]
This quotient is fixed by $F^e$ and is greater than one at
every positive point. Its product along $e$ consecutive steps
is $g$, whence $g\circ F=g$ and $g>1$ on the positive torus.
Also $f\circ F=fg$ by telescoping, so $f$ is nonperiodic.

This proves $(2)\Rightarrow(4)$.

\begin{remark}\label{rem:smooth}
On the positive real torus \eqref{eq:affine-conserved} always
has smooth positive solutions with $r=1$ and $g$ nonconstant.
Define
\[ p_n(x)=1/(F^n(x))_1,\qquad v(x)=-\frac{\sum_{n\in\Z} n p_n(x)}{\sum_{n\in\Z} p_n(x)} . \]
On compact sets $p_n\ll\exp(-c n^2)$ for some $c>0$ by
Theorem~\ref{thm:growth}. In logarithmic coordinates its
derivatives of order $k$ are $O_k((1+|n|)^{2k}p_n)$, by the
exponent bound, positivity and the quotient rule. Thus $v$ is
smooth and $v\circ F=v+1$. Take $g=3+\cos(2\pi v)$ and
$f=g^v$. The function $g$ is nonconstant since the image of
$v$ contains an interval of length one.
\end{remark}

\subsection{Linear recurrences in the absence of opposite rows}\label{sec:noopp}

Assume $C$ has no opposite rows. We show that forward regularity
on a common nonempty open set gives a common Laurent denominator
in both time directions. Theorem~\ref{thm:affine-shear}(2) will
then give periodicity in degree zero.

Every complex prime of the full torus returns after one or
three updates. If it divides no exchange binomial of the
current update, all coordinate orders vanish after one update.
Otherwise the prime comes from the quotient torus
(Section~\ref{sec:quot-torus}), and passage to a complex factor
preserves the set of partners. Since no factor is mixed,
$Cs\ne0$ and $v=0$ in Lemma~\ref{lem:return-step}. Thus all
coordinate orders vanish after three updates. As in
Section~\ref{sec:prime-charts}, the logarithmic Jacobian gives
a normalized prime order at each return. Running the updates
backwards gives the inverse, so first return permutes the pairs
of a parity and a prime of the full torus, reversing parity.

Let $\mu_i$ update color $i$, so $F=\mu_1\circ\mu_0$.
Index each chart by the original vertices. To find the order
of $f_n$ at a prime of the initial torus, follow its returns
in both directions. At the last return at or before time $2n$,
the expression for $f_n$ is one of
\[ f,\qquad f\circ\mu_1,\qquad f\circ F , \]
according as $0$, $1$ or $2$ updates remain. The orders of these
three functions range over a finite set as the prime varies.
This bounds the orders of $f_n$ uniformly in $n$ and the prime.

Suppose only finitely many primes occur as poles of the $f_n$
for $n\ge0$ in the initial torus. Pair each pole of the three
functions above with its chart parity, respectively $0,1,0$.
Each pair has a finite return orbit. Otherwise it has infinitely
many distinct predecessors of parity zero. From each such
predecessor in the initial chart, advance to the given pole
and then by the indicated zero, one or two updates. The total
time is even, say $2n$, and the predecessor is a pole of $f_n$,
a contradiction. Hence all poles, even for negative $n$, lie
in the union of these finite orbits. The uniform order bound
gives a common Laurent denominator for all $f_n$. Thus every
$f$ of degree zero satisfying the forward regularity condition
is periodic. These functions share a common period by the
argument in Section~\ref{sec:upper}. This proves
Theorem~\ref{thm:affine-shear} in the absence of opposite rows.

Finally we obtain $(4)\Rightarrow(1)$ in
Theorem~\ref{thm:affine-conserved}. Indeed, \eqref{eq:affine-conserved}
gives a first-order recurrence with multiplier $g\circ F^j$
on the class $n\equiv j\bmod r$. Thus the polynomial
$\prod_{j=0}^{r-1}(T-g\circ F^j)$ gives a recurrence at step $r$
on all classes. Without opposite rows this would force $f$ to
be periodic.

\section{The periods of ratios and characters}\label{sec:chars}

Assume that $C_i=-C_j$ for some $i,j$. We determine the periods
in Theorem~\ref{thm:affine-conserved}. The key observation is that
we can sometimes replace two simultaneous exchanges by a transposition
without changing any exchange ratio. When $A^2\ne B^2$ this reduces
the problem to a finite $T$-system with frozen coefficients.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:weights}
The least common period $e$ of the exchange ratios is $2$, $8$
or $10$, with $e=2$ if and only if $A^2=B^2$. All three values
occur. If $e>2$, there is a color-preserving involution $\tau$
of the vertices that commutes with $A,B$ and satisfies
\[ (F^{e/2}(x))^C=\tau(x^C). \]
Every character with $p=q=0$ is periodic. The least common
period $h$ of these characters satisfies
\[ h=\operatorname{lcm}(e,h_K),\qquad h\le\max(30,2d), \]
where $h_K$ is defined in \eqref{eq:period-k}.
\end{theorem}

\subsection{Reduction to two red components}\label{sec:two-red}

Since $A,B$ have disjoint supports, $A_i=B_j$ and $B_i=A_j$.
In particular $i,j$ have the same vertex color and $\delta_i=\delta_j$.
Moving the factors of $B$ to the left and applying these
identities in turn gives, for integers $s,t\ge0$,
\[
 e_i^{\mathsf T}A^sB^t=
 \begin{cases}
 e_i^{\mathsf T}A^{s+t}&t\ \text{even},\\
 e_j^{\mathsf T}A^{s+t}&t\ \text{odd}.
 \end{cases}
\]
For $s=0$ and $t=2$ we see that $\Delta=A^2-B^2$ has zero rows
at $i,j$ and hence, by $D$-symmetry, zero columns there as well.

The formula also shows that a walk from $i$ ends in the red
component of $i$ or of $j$ according as it uses an even or an
odd number of blue edges. By connectedness these are the only
red components. If they are distinct, every blue edge joins
them. There are then exactly two blue components. Indeed the
same argument with the edge colors interchanged gives at most
two, and each blue step changes both the red component and the
vertex color.

If the red graph is connected, we pass to the \emph{double}
\[ A'=\begin{pmatrix}A&0\\0&A\end{pmatrix},\qquad B'=\begin{pmatrix}0&B\\ B&0\end{pmatrix}, \]
with the original coloring on each copy. Blue edges connect
the two red copies, and row $i$ of $A'-B'$ in the first copy
is opposite to row $j$ in the second. Equal initial values
on the two copies recover the original system.

We may therefore begin with two red components $R,S$, using
the same letters for their adjacency matrices. We call the
vertices $i\in R,j\in S$ the \emph{roots}. In this ordering
\[ A=\begin{pmatrix}R&0\\0&S\end{pmatrix},\qquad B=\begin{pmatrix}0&P\\ Q&0\end{pmatrix},\qquad RP=PS. \]
Write $X,Y$ for the color classes of $R$ and $W,Z$ for those
of $S$, with $i\in X$ and $j\in W$. We call these four sets the
\emph{corners}. The blue components join $X$ to $Z$ and $W$ to
$Y$.

Let $N=\ker A\cap\ker B$. As in Section~\ref{sec:rows}, group
the indices according to the rows of $C$ up to sign.
A class $H$ is \emph{balanced} if $C\one_H=0$. Two classes are
\emph{adjacent} if an edge joins them. We use the $D$-inner
product for orthogonality and projections throughout this section.
We measure the length of a path in edges, counting a pair of
leaves at either end as a single level
(Appendix~\ref{sec:spectra}).

\begin{lemma}\label{lem:two-diagrams}
Suppose there are two red components and two opposite rows.
Up to relabeling and interchange of $A,B$, one of the following holds.
\begin{enumerate}
\item $\Delta=0$. Every class adjacent to an unbalanced class
is balanced and its indicator is orthogonal to $N$.
\item In the notation of Appendix~\ref{sec:short}, we have either a
path of length four rooted at its midpoint with $|W|\le2$, or two
diagrams of type $\widehat E_7$ and two paths of length three.
For either edge color the components are nonisomorphic and
$\operatorname{Spec}(A|_K)\subseteq\{0,\pm1,\pm2\}$.
\item All four diagrams have type $\widehat E_8$. After identifying
the red copies we have $P\ne R$.
\end{enumerate}
\end{lemma}

We prove the lemma in Appendix~\ref{app:diagrams}. Cases (2) and (3)
lead to $A_3\otimes A_3$ and $A_4\otimes A_4$, respectively.
Their half-periods are eight and ten layers, with two layers
per application of $F$.

\subsection{Interchanging two variables}\label{sec:swap}

We work with the positive logarithmic recurrence
\eqref{eq:affine-log} for the two staggered copies.
We may now choose any $i,j$ with $C_i=-C_j$ and $D_{ii}=D_{jj}$.
By $D$-symmetry, $\zeta=e_i+e_j$ belongs to $K$.

\begin{lemma}\label{lem:swap}
If we interchange the values at $i,j$ whenever they are due for
an update, then at every layer all exchange ratios agree with
those of the original system. The projection of $u_t$ onto
$N\cap\zeta^{\perp_D}$ also remains unchanged.
\end{lemma}

\begin{proof}
The exchange sums at $i,j$ coincide. Replacing both sums by
the product of the two old values interchanges these values.
Thus the logarithmic recurrence changes by a multiple of
$\zeta$. Let $d_t=\widetilde u_t-u_t$ be the change in the
logarithms, starting from $d_0=d_1=0$. Whenever $d_t\in K$
the nonlinear terms cancel, giving
$d_{t+1}+d_{t-1}=Md_t+\gamma_t\zeta$ for some $\gamma_t$.
Since $M$ preserves $K$ and annihilates $N$, induction gives
$d_t\in K$ and $d_t\perp_D(N\cap\zeta^{\perp_D})$ for all $t$.
\end{proof}

\step{Deleting the pair}
Write $A_0,B_0$ for the restrictions to the remaining vertices.
The columns of $A$ at $i,j$ restrict to vectors $f,g$, respectively.
For $B$ their order is reversed by $D$-symmetry. Thus
\[
 A=\begin{pmatrix} A_0&f&g\\ f^*&0&0\\g^*&0&0\end{pmatrix},
 \qquad
 B=\begin{pmatrix} B_0&g&f\\ g^*&0&0\\f^*&0&0\end{pmatrix},
\]
where $f^*=f^{\mathsf T}D_0/D_{ii}$ for the restricted symmetrizer
$D_0$, and likewise for $g$. Multiplying these matrices shows that
commutation is equivalent to
\begin{equation}\label{eq:cut-grid}
 A_0B_0=B_0A_0,\qquad A_0f=B_0g,\qquad A_0g=B_0f,\qquad f^*f=g^*g .
\end{equation}
In particular
\begin{equation}\label{eq:deleted-square}
 \Delta=(A_0^2-B_0^2)\oplus 0_{\{i,j\}}.
\end{equation}

\step{Frozen coefficients}
In one staggered copy update the color opposite to $i,j$ first.
The values at $i,j$ alternate between $(\alpha,\beta)$ and
$(\beta,\alpha)$, starting with their initial values. We claim
that two frozen variables give exactly these exchanges on the
remaining vertices.

Write $\sigma_\ell=1$ on the first color and $-1$ on the other.
The mutable exchange matrix from Section~\ref{sec:layers} on
this copy has entries $b_{k\ell}=\sigma_\ell(A_0-B_0)_{\ell k}$.
Adjoin the frozen rows $\pm(f-g)^{\mathsf T}$ for $\alpha,\beta$.
They are supported on the first color. Since $f,g$ have disjoint
supports, the red and blue terms at $k$ acquire the factors
$\alpha^{f_k}\beta^{g_k}$ and $\alpha^{g_k}\beta^{f_k}$, respectively.

In a column $\ell$ of the other color, mutation of the first color
adds $\sum_k((B_0)_{\ell k}f_k-(A_0)_{\ell k}g_k)$ to the first frozen
row and the same expression with $f,g$ interchanged to the second.
Both sums vanish by \eqref{eq:cut-grid}. Thus the first update
negates the frozen rows, and the second leaves them unchanged
since they vanish in its columns. The mutable matrix reverses at
each update by commutation. After two updates only the frozen
rows have changed, exchanging the roles of $\alpha,\beta$.

\subsection{The finite squares}\label{sec:diagrams}

In each square below the rows are red paths and the columns
are blue paths. We arrange $f-g$ in the same order as the
vertices to specify the first frozen row of Section~\ref{sec:swap}.

\step{Type $\widehat E_8$}
Number each red copy from the center $1$ outward along the arms
of lengths $1,2,5$ in that order. Bars distinguish the second copy.
All edges are simple, so $D$ is scalar and $Q=P^{\mathsf T}$.
Identifying the copies gives $S=R$ and $RP=PR$. Since
$P\delta_S=2\delta_R$ and $P^{\mathsf T}\delta_R=2\delta_S$,
taking the scalar product with $\delta_R$ and $\delta_S$,
respectively, gives $\|\delta_R\|_2=\|\delta_S\|_2$.
Thus the two restrictions of $\delta$ agree and both are
$(6,3,4,2,5,4,3,2,1)^{\mathsf T}$.

The vector $e_9$ at the end of the long arm is \emph{cyclic}
for $R$. Indeed, if the vectors $R^m e_9$, $m\ge0$, did not
span the space, their orthogonal complement would contain an
eigenvector. It would vanish along the long arm and at the
center. The remaining arms have disjoint spectra $\{0\}$ and
$\{\pm1\}$, so the equation at the center forces the vector to
vanish everywhere. Since $PR^me_9=R^mPe_9$, it suffices to
determine $Pe_9$. The blue neighbors of $\bar9$ have total
label two, so $Pe_9=e_8$ or $e_4$. The first choice gives $P=R$, excluded in case (3).

To construct the second pair, delete $5,\bar5$. Each red copy
splits into two paths of type $A_4$, which we arrange as follows.

\[
 \begin{matrix}
 6&7&8&9\\
 \bar2&\bar1&\bar3&\bar4\\
 4&3&1&2\\
 \bar9&\bar8&\bar7&\bar6
 \end{matrix}
 \qquad\qquad
 f-g=\operatorname{diag}(1,-1,1,-1).
\]
The red neighbors of $i=5$ occupy the odd diagonal positions,
and those of $j=\bar5$ the even ones. For the blue graph we take
the columns as paths and interchange the two attachments. Transposing the square
shows that the blue components also have type $\widehat E_8$.
The graph is connected and bipartite by the parity of the sum
of the two indices, with $i,j$ on the odd side.

To check \eqref{eq:cut-grid}, the two path matrices commute
and $f,g$ have equal norm. Each site next to the diagonal has
one horizontal and one vertical neighbor there, of opposite
signs. This gives $A_0f=B_0g$ and $A_0g=B_0f$. We have $Pe_9=e_4$, so cyclicity identifies this pair with No.~36 of
Table~\ref{tab:affine-periods}.

Only $5,\bar5$ can have opposite rows. Indeed $\Delta$ kills
their coordinate vectors and no others, since every site of
the square has a site at horizontal distance two. Rotation by
a half-turn on the square interchanges the two red copies.

\step{Type $\widehat E_7$}
In the $\widehat E_7$ family of case (2) use the corners
$X,Y,Z,W$ of Appendix~\ref{sec:short}, interchanging edge colors
if necessary. Delete the centers $i\in Y,j\in Z$. Their rows
are opposite and $D_{ii}=D_{jj}$. Number the remaining vertices
$y_1,y_2$ of $Y$ and $z_1,z_2$ of $Z$ so that $y_a,z_a$ share
a neighbor $U_a$ of label three. Let $V_a$ be the long leaf
adjacent to $y_a,z_{3-a}$ and $w$ the internal vertex in $W$.
We obtain
\[
 \begin{matrix}
 U_1&y_1&V_1\\
 z_1&w&z_2\\
 V_2&y_2&U_2
 \end{matrix}
 \qquad\qquad f-g=\operatorname{diag}(1,-1,1)
 \quad\text{on the square}.
\]
The short leaf and the terminal vertices in $W$ become isolated.
Their exchange sums are $\alpha^k+\beta^k$ for $k=1$ or $2$,
so their variables have period four layers.

\step{The midpoint}
If $W$ is a singleton, split it into $w_1,w_2$ with identical
outgoing entries. Divide the diagonal weight and each incoming
entry in half. Indeed the entries from $Y$ are two and those
from $Z$ are two or four by Appendix~\ref{sec:short}.
The equal-coordinate embedding is isometric and intertwines
both matrices. They vanish on the difference line, so they
still commute. Equal initial values recover the original system.

Now $W=\{w_1,w_2\}$. Delete the midpoint $i$ in $X$ and $j=w_1$.
Their rows are opposite and the masses and labels give $D_{ii}=D_{jj}$.

With four leaves let $a_{rs}$ be the leaf adjacent to
$y_r\in Y$ and $z_s\in Z$ for $r,s\in\{1,2\}$. This gives
\[
 \begin{matrix}
 a_{11}&y_1&a_{12}\\
 z_1&w_2&z_2\\
 a_{21}&y_2&a_{22}
 \end{matrix}
 \qquad\qquad
 f-g=\begin{pmatrix}0&1&0\\-1&0&-1\\0&1&0\end{pmatrix}.
\]

With two leaves $a_1,a_2$ we have $Z=\{z\}$. Let $u$ be the
midpoint label and $v$ the common leaf label, so $k=2v/u$
is one or two. The blue paths are $(a_1,z,a_2)$ and
$(y_1,w_2,y_2)$. The red edge entries between corresponding vertices
are $k$ from the first path to the second and $2/k$ in reverse.
The frozen row is $1$ at $y_1,y_2$, $-k$ at $z$ and zero elsewhere.
We obtain these two cases by identifying the outer columns below.
\[
 \begin{matrix}
 a_1&y_1&a_1\\
 z&w_2&z\\
 a_2&y_2&a_2
 \end{matrix}
 \qquad\qquad
 \begin{matrix}
 y_1&a_1&y_1\\
 w_2&z&w_2\\
 y_2&a_2&y_2
 \end{matrix}
\]
Use the left square for $k=1$ and the right one for $k=2$,
repeating the frozen entries along with the vertices. Each vertex
in the middle column has two horizontal neighbors of equal value. Thus the
embedding by repetition intertwines both adjacency matrices and
carries $f,g$ to their lifts on the square. In particular
$A_0f=B_0g$ and $A_0g=B_0f$ still hold. Equal initial values in
the outer columns recover the folded recurrence.

\subsection{The period of the exchange ratios}\label{sec:joint}

Take the horizontal path of $A_n\otimes A_n$ as the first factor.
Choose the two bipartitions so that the vertices we update first
are the pairs of equal signs. This gives the exchange matrix
of \cite[(7.3)]{IIKKN}. Both Coxeter numbers are $n+1$, and
the two diagram involutions reverse the paths. Their product
is the half-turn $\tau$.

After $L=2(n+1)$ layers the seed on the square returns up to
$\tau$. Indeed, Inoue et al.\ \cite[Theorems~7.1(i) and~5.2]{IIKKN}
give this permutation first for the tropical coefficients and
then for the seed with principal coefficients. The proof of
\cite[Theorem~4.6]{FZIV} gives the same permutation for arbitrary
coefficients. Here the two omitted variables are frozen, with
initial coefficient $(\alpha/\beta)^{f_k-g_k}$ at $k$ in
$\operatorname{Trop}(\alpha,\beta)$. In the folded case we
repeat the entries on the square before applying periodicity.
The half-turn commutes with reflection in the middle column,
so the identity descends. We may specialize $\alpha,\beta$ to
any positive values.

In $L$ layers we interchange $i,j$ exactly $n+1$ times. We therefore
extend $\tau$ to fix them for $n=3$ and to interchange them for
$n=4$. We also let $\tau$ fix any isolated vertices. These occur
only for $n=3$, so their variables return after $L$ layers.
The half-turn preserves $f-g$ for $n=3$ and negates it for $n=4$.
Thus the extended permutation preserves vertex colors and commutes
with $A,B$. The modified logarithms satisfy
$\widetilde u_{t+L}=\tau\widetilde u_t$ for either starting color,
since reversing the order of the two updates inverts the map
and $\tau$ is an involution. Lemma~\ref{lem:swap} now gives
\begin{equation}\label{eq:half-turn}
 v_{t+L}=\tau v_t,\qquad (F^{n+1}(x))^C=\tau(x^C).
\end{equation}
The second equality holds as a rational identity since it holds
for positive data. If we split $W$, we now restrict the original
dynamics to equal values at $w_1,w_2$, both fixed by $\tau$.

To see that $e>1$, choose a vertex $k$ of color one on the
square. Its ratio
involves only color zero, so $(F(x))^{C_k}$ is $x^{-C_k}$ times
a function of color one. In particular it differs from $x^{C_k}$.

By \eqref{eq:deleted-square} we have $\Delta\ne0$ in every square,
since two sites at vertical distance two give a nonzero entry.
We can use the middle column after folding, and splitting a
vertex adds only a common zero direction. For $n=3$ the half-turn
interchanges $y_1,y_2$, whose red neighbors in $X$ differ.
Hence $e\mid8$ and $e\nmid4$, giving $e=8$. For $n=4$ it
interchanges the opposite rows at $5,\bar5$, so $e\mid10$
and $e\nmid5$. If $e=2$, then
$(F(x))^{C_k}=(F^5(x))^{C_k}=x^{C_{\tau k}}$ by \eqref{eq:half-turn}.
Comparing exponents on color zero gives $C_{\tau k}=-C_k$,
impossible for $k$ on the square. Thus $e=10$.

\step{The case $A^2=B^2$}
In case (1) we have $2MC=0$, so $M$ kills $E$ and
$v_{t+1}+v_{t-1}=C\varphi(v_t)$. By evenness, $\varphi(v_t)$
is constant on each row class. Only unbalanced classes contribute
to the right side, which therefore vanishes on those same classes
by Lemma~\ref{lem:two-diagrams}. Hence $v_{t+2}=-v_t$ there.
The right side has period two, so $v_{t+4}=v_t$. Since $e\ne1$,
we obtain $e=2$.

\step{Connected red diagram}
The double has isomorphic red components, excluding case (2).
In case (3) the identification of the copies is unique since
the arms of $\widehat E_8$ have distinct lengths. The opposite
roots would both be vertex $5$, contrary to $i\ne j$.
Thus the double satisfies case (1), giving $\Delta=0$ and
$e=2$ on specialization.

\step{The joint spectrum}
For each joint eigenvalue pair $(\lambda,\mu)$ of $A,B$ write
$\lambda=2\cos(\pi r)$ and $\mu=2\cos(\pi s)$ with
$0\le r,s\le1$. Applying the argument of Section~\ref{sec:degree}
to each matrix shows that $r,s$ are rational. Recall that
$\operatorname{den}$ denotes the positive denominator in lowest
terms and that an empty least common multiple is one.

\begin{proposition}\label{prop:joint}
The least common period of the exchange ratios is
\[ e=2\operatorname{lcm}_{\lambda^2\ne\mu^2}\{\operatorname{den}(r+s),\operatorname{den}(r-s)\}. \]
\end{proposition}

\begin{proof}
If $\Delta=0$, the formula gives $e=2$ as required. Otherwise
simultaneous diagonalization gives a joint eigenvector with
$\lambda^2\ne\mu^2$. Take any such vector. If we split $W$, lift
the vector to equal coordinates first. As an eigenvector of
$\Delta$ with nonzero eigenvalue it vanishes at the deleted pair
by \eqref{eq:deleted-square}. It therefore restricts to a joint
eigenvector of $A_0,B_0$ and vanishes at the isolated vertices.
In the folded case we lift it to the square by repeating the
outer column.

The adjacency matrix of the path $A_n$ has eigenvectors
$(\sin(jk\pi/(n+1)))_{j=1}^n$ with eigenvalues
$2\cos(k\pi/(n+1))$, $1\le k\le n$. Thus $r,s$ are of the form
$k/(n+1)$. For $n=3$ one of $r,s$ must be $1/2$ and the other
$1/4$ or $3/4$. For $n=4$ neither $r+s$ nor $r-s$ is integral,
and $n+1=5$ is prime. In either case both denominators equal
$n+1$, giving the asserted formula.
\end{proof}

\subsection{The period of the characters}\label{sec:kernel}

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
We have determined $e$. Since $v_t=Cu_t$, the projection of
$u_t$ onto $E=K^{\perp_D}$ returns after $2e$ layers.
We first prove the same for $N$, the zero eigenspace of $M|_K$.
The homogeneous recurrence there has period four, which divides
$2e$, so the period of the forcing alone does not rule out resonance.

\step{The common kernel}
If $z_{t+1}+z_{t-1}$ has period
$k\equiv2\bmod4$, then $z_t$ has period $2k$. Indeed
$d_t=z_{t+k}-z_t$ satisfies $d_{t+2}=-d_t$, hence
$d_{t+k}=-d_t$ and $z_{t+2k}=z_t$.

In case (1) the projection of $\varphi(v_t)$ onto $N$ has
period two. Indeed each class contributing to this projection
has only balanced neighbors by Lemma~\ref{lem:two-diagrams},
so $v_{t+2}=-v_t$ there. This gives period four on $N$.
For a connected red diagram specialize from the double,
whose common kernel is $N\oplus N$.

In cases (2) and (3) the modified system returns after $2e$
layers. By Lemma~\ref{lem:swap} the same holds on
$N\cap\zeta^{\perp_D}$. To recover the last component, it suffices
to control the pairing with any vector of $N$ not orthogonal to
$\zeta$, if one exists.
\begin{itemize}
\item In type $\widehat E_7$ the equations at the short leaf
force every vector in $N$ to vanish at both centers. Thus
$N\subseteq\zeta^{\perp_D}$.
\item At a midpoint work first with two vertices in $W$.
The vector $e_{w_1}-e_{w_2}$ belongs to $N$ and pairs
nontrivially with $\zeta$. Since the diagonal weights agree,
its pairing with $u_t$ is proportional to
$\log(X_{t,w_1}/X_{t,w_2})$. The exchange sums agree, so this
pairing changes sign after two layers. For a singleton $W$ we
restrict to equal coordinates, which identify the original
kernel isometrically with the corresponding subspace of $N$.
\item In type $\widehat E_8$ the half-turn fixes $\zeta$ and
preserves $N$, so it fixes the orthogonal projection of $\zeta$
onto $N$. By \eqref{eq:half-turn} we have
$\varphi(v_{t+10})=\tau\varphi(v_t)$. Along this projection
the forcing therefore has period ten, giving period twenty
for the solution.
\end{itemize}

\step{The spectrum in type $\widehat E_8$}
We check that $A|_K$ has spectrum $\{0,\pm1,\pm2\}$.
On $\operatorname{im}\Delta$ the two matrices act as on the
square, since the image is invariant and its vectors vanish
at the deleted pair. In the product sine basis each eigenvalue of
the horizontal $A_4$ occurs twice on this image, once for each
vertical eigenvalue of different absolute value.
This accounts for both occurrences of each root of
$t^4-3t^2+1$ in the two red diagrams. By Appendix~\ref{sec:spectra}
only $0,\pm1,\pm2$ remain on $\ker\Delta$. Each occurs on $K$,
since changing the sign on one red component sends a joint
eigenvector for $(\lambda,-\lambda)$ to one for $(\lambda,\lambda)$.

\step{The remaining eigenspaces}
Let $h_0=\operatorname{lcm}(e,h_K)$. We show that $2h_0$ layers
suffice modulo the extreme eigenspaces of $M$. This already
holds on $E$ and $N$. On $K$ we have $M=A=B$. For each nonzero eigenvalue $\lambda\in(-2,2)$ of $A|_K$,
let $w_t$ be the projection of $u_t$ onto its eigenspace. Since the forcing has period $2e$,
$w_{t+2e}-w_t$ solves the homogeneous recurrence with roots
$\rho=\exp(\pm\pi\mathrm i r_\lambda)$. We have
$\rho^{2h_0}=1$ but $\rho^{2e}\ne1$. Indeed for $e=2$ equality
would force $\lambda=0$, while for $e=8,10$ the only possibilities
are $\lambda=\pm1$ and $3\nmid 2e$. Summing the differences at
$t,t+2e,\ldots,t+2h_0-2e$ gives zero by the geometric sum,
so $w_{t+2h_0}=w_t$.

The two extreme eigenspaces of $M$ span the plane $U$ generated by
the restrictions of $\delta$ to the two colors, extended by zero.
Thus $u_{t+2h_0}-u_t\in U$. Every exponent with $p=q=0$
annihilates this plane, also on each color separately.
This proves periodicity on both staggered copies, first on
positive initial data and hence as a rational identity.

\step{Minimality and the bound}
We have proved $h\mid h_0$. Since the exchange ratios have
weights zero, $e\mid h$. To prove $b_\lambda\mid h$ for each
$\lambda\in(-2,2)$ in the spectrum of $A|_K$,
take a nonzero vector $w\in K$ with $Aw=\lambda w$. Adding
$\cos(\pi t r_\lambda)w$ to a logarithmic solution $u_t$ gives
another solution, since the addition leaves $Cu_t$ unchanged
and solves the homogeneous recurrence. Both solutions return
modulo $U$ after $2h$ layers. Indeed the integral exponents of
weights zero span the annihilator of $U$ and can be restricted to
either color. Taking the difference at $t=0,2h$ gives
$(\cos(2\pi h r_\lambda)-1)w\in U$. Since $w\perp_D U$,
we have $b_\lambda\mid h$.

For $e=8,10$ all $b_\lambda$ divide six, giving $h\le30$.
For $e=2$ every nonzero eigenvalue of $A|_K$ occurs on each
red component, since $Aw=Bw=\lambda w\ne0$ precludes vanishing
on either component when there are two. On a path with terminal
leaves or a cycle, Appendix~\ref{sec:spectra} gives
$b_\lambda\mid m$ for $\lambda\ne0$, where $m$ is the length
of the path or half the length of the cycle. Thus $h\le2m\le2d$.
For every other diagram the denominators together with two
have least common multiple at most $30$.

The two-site cycle and Nos.~38 and~36 of
Table~\ref{tab:affine-periods} realize $e=2,8,10$, respectively.
\end{proof}

Since every exchange ratio has weights zero, condition (5) implies (2). This
establishes the equivalence of all five conditions in
Theorem~\ref{thm:affine-conserved}.
For pairs satisfying these conditions the least universal period of the exchange
ratios is $\operatorname{lcm}(2,8,10)=40$.

Without opposite rows, equality of the squares does not imply
periodicity. Take $A=\left(\begin{smallmatrix}0&4\\1&0\end{smallmatrix}\right)\otimes I_2$
and $B=I_2\otimes\left(\begin{smallmatrix}0&2\\2&0\end{smallmatrix}\right)$.
Here $D=\operatorname{diag}(1,1,4,4)$ and
$\delta=(2,2,1,1)^{\mathsf T}$. Both squares equal $4I_4$,
but no row of $A$ equals a row of $B$.

\section{Linear recurrences and invariant Laurent polynomials}\label{sec:exact}

\subsection{A power of the map in monomial coordinates}

For the remainder of this section suppose $C$ has opposite
rows. Let $h$ be the least common period of the characters with
$p=q=0$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:affine-shear}]
Let $d_0,d_1$ be the greatest common divisors of the labels
$\delta_i$ on the two colors. They are coprime by primitivity,
and each divides twice the other since $A\delta=2\delta$.
For $p=0$ the two colors contribute $-q$ and $q$ to $p$.
Thus the least positive value of $q$ is
$q_v=\operatorname{lcm}(d_0,d_1)\in\{1,2\}$.
Choose characters $v,u$ of weights $(0,q_v)$ and $(1,q_u)$,
respectively. Together with a basis $z$ of the common kernel
of the weights they form a basis of the character lattice.
Indeed, we can eliminate first $p$ using $u$ and then $q$ using $v$.

Under the scaling $x_i\mapsto \zeta^{\delta_i}\eta^{\epsilon_i\delta_i}x_i$
with $\zeta,\eta\in\C^\times$, a character of weights $(p,q)$
is multiplied by $\zeta^p\eta^q$. We use the same terminology
for a rational function with this transformation law. By the
exchange relations, $X_i(j)$ is multiplied by
$\zeta^{\delta_i}\eta^{j\delta_i}$.
Hence composition with $F^h$ sends weights $(p,q)$ to $(p,q+2hp)$.
The two parameters act by independent dilations of $u,v$ and
fix $z$, so the invariant field for this action is $\C(z)$. Thus
$g_1=(v\circ F^h)/v$ and $g_2=(u\circ F^h)/(uv^k)$
depend only on $z$. Their coefficients are rational since the
change of monomial coordinates is unimodular.

\step{Dependence on time}
The weights of $(F^n)_i$ are $\delta_i(1,2n+\epsilon_i)$.
Over $\C(z)$ this function is therefore a monomial in $u,v$
with exponents $\delta_i$ and $\delta_i(2n+\epsilon_i-q_u)/q_v$,
respectively. Substituting $F^h$ gives
\[ \frac{(F^{n+h})_i}{(F^n)_i}=(v^k g_2)^{\delta_i}g_1^{\delta_i(2n+\epsilon_i-q_u)/q_v}. \]
Let $L$ be a homomorphism from the multiplicative group generated
by the coordinates of all iterates to $(\R,+)$. The group contains
$g_1=(v\circ F^h)/v$ and $v^k g_2=(u\circ F^h)/u$. Set
\[ W_L=\frac{L(g_1)}{h q_v},\qquad V_L=\frac{L(v^k g_2)}{h}-(h+q_u)W_L . \]
Applying $L$ to the quotient and summing along each residue class gives
\begin{equation}\label{eq:additive-law}
 L((F^n)_i)=\delta_i\big((n^2+\epsilon_i n)W_L+nV_L\big)+r_{i,L}(n),
 \qquad r_{i,L}(n+h)=r_{i,L}(n).
\end{equation}

Take $L$ to be the order at any prime of $\Z[(x')^{\pm1}]$
for any cluster $x'$. The Laurent phenomenon makes the left side
nonnegative for every $n$, so $W_L\ge0$. Thus $g_1$ is an
integral Laurent polynomial in every cluster. In the initial
cluster, for an irreducible Laurent polynomial $P$
over $\Q$, compare the leading terms in \eqref{eq:additive-law}
and Proposition~\ref{prop:affine-return}. We obtain
\[ \ord_P g_1=4h q_v\beta_P\quad(P\in\mathcal S),\qquad \ord_P g_1=0\quad(P\notin\mathcal S). \]
Every factor of the exchange binomial at an opposite pair is
mixed and hence divides $g_1$. This gives a zero on the unit torus.

Next take $L$ to be evaluation of the logarithm at a positive
point, or the weight in a direction $w$.
Theorems~\ref{thm:growth} and~\ref{thm:degree} give the formula
for $c$ and the equality of support functions
$\psi(w)=h_{g_1}(w)/(h q_v)$. In particular $g_1>1$ on the
positive torus. Since $c\circ F=c$, the identity $g_1\circ F=g_1$
holds there and hence rationally.

\step{Linear recurrences}
Suppose $f\in\C(x)^\times$ has degree zero and satisfies the
forward regularity condition in Theorem~\ref{thm:affine-shear}(1).
Scaling by $t^\delta$ multiplies $u$ by $t$ and fixes $v,z$,
so $f\in\C(z)(v)$. The functions $f_{hn}=f(z,g_1^n v)$ for
$n\ge0$ have only finitely many possible poles in $v$ over
$\overline{\C(z)}$. Indeed, the unimodular change of coordinates
preserves finiteness of the set of denominator factors, and each
factor has only finitely many nonzero roots in $v$. A pole of
$f$ at $\lambda\ne0,\infty$ would give the distinct poles
$g_1^{-n}\lambda$, since $g_1$ has infinite multiplicative order.
Thus $f\in\C(z)[v^{\pm1}]$.

Conversely, if $f=\sum_{j\in J}b_j(z)v^j$ as in the theorem, then
\[ f_{hn}=\sum_{j\in J} b_j(z)v^j(g_1^j)^n . \]
The multipliers $g_1^j$ are distinct. The Vandermonde determinant
therefore forces every recurrence polynomial at step $h$ to
vanish at each $g_1^j$. The product of the corresponding linear
factors works on multiples of $h$, and hence on every residue
class by composition with $F$, since $g_1$ is invariant. This
proves (1) and gives the minimal polynomial at step $h$.

The same calculation at any multiple of $h$ gives minimal order
$|J|$. A recurrence of order $m$ at step $s$ gives one of
order at most $m$ at every multiple of $s$, by taking the
characteristic polynomial of the corresponding power of the
companion matrix. Taking a common multiple of $s$ and $h$ shows
that $m\ge|J|$.

Finally, if $f$ has period $r$, its minimal polynomial at
step $h$ divides $T^r-1$. Since $g_1$ has infinite multiplicative
order, only $j=0$ can occur. Conversely, $F^h$ fixes $\C(z)$
pointwise.
\end{proof}

To finish the proof of Theorem~\ref{thm:affine-conserved}, take
$f=\prod_{j=0}^{h-1}(v\circ F^j)$. Then $f\circ F=fg_1$ by
telescoping. Since $g_1>1$ at every positive point and has a
zero on the unit torus, $f$ is nonperiodic and $g_1$ is nonconstant.

We can now describe all $f\in\C(x)^\times$ satisfying
\eqref{eq:affine-conserved} for some $r>0$. They are precisely
$v^j b_0(z)$ with $j\in\Z$ and $b_0\in\C(z)^\times$.
As in Section~\ref{sec:noopp}, such an $f$ satisfies a recurrence
and so lies in $\C(z)[v^{\pm1}]$. At a common multiple of $r,h$
its multiplier is a power of $g\in\C(z)^\times$. Distinct powers
of $v$ have distinct multipliers at this step, so only one power
occurs. Conversely, each such function satisfies
\eqref{eq:affine-conserved} at step $h$ with multiplier $g_1^j$.
It is nonperiodic exactly when $j\ne0$.

\subsection{The five exceptional quivers}

For quivers we can describe exactly when the ratios are
periodic but $F$ does not invert all of them.
We use the numbering of Galashin and Pylyavskyy \cite[Figure~22]{GPA}.

\begin{proposition}\label{prop:opposite}
Suppose $A,B$ are symmetric and $C_i=-C_j$ for some $i,j$.
The rows of $C$ can be paired with their negatives except in
the five cases of Table~\ref{tab:affine-periods}, up to relabeling
and interchange of $A,B$. The last two columns give
the least common periods $e$ of the exchange ratios and $h$ of the
characters with $p=q=0$.
\end{proposition}

In each red component we number the vertices starting at one.
For $\widehat E_6,\widehat E_7,\widehat E_8$ we start at the center
and number the arms outward in succession, in the order of lengths
$(2,2,2),(1,3,3),(1,2,5)$, respectively. For $\widehat D_l$
we take the path from $3$ to $l-1$, attaching leaves $1,2$ at
the first end and $l,l+1$ at the last. For $\widehat A_l$ we
use cyclic order, with a double edge for $l=1$.
For each vertex of the first component in turn, the third column
lists its blue neighbors in the second component. A repeated
neighbor indicates a double edge.

\begin{table}[ht]
\centering
\caption{Periods for the five exceptional quivers of \cite[Figure~22]{GPA}.}
\label{tab:affine-periods}
\small
\begin{tabular}{@{}cllrr@{}}
\toprule
No. & Red components & Blue neighbors & $e$ & $h$\\
\midrule
36 & $\widehat E_8,\widehat E_8$ & $(3,5,7)\; (4,6)\; (1,8)\; (2,9)\; (1,6)\; (2,5)\; 1\; 3\; 4$ & 10 & 30\\
37 & $\widehat E_6,\widehat A_5$ & $(2,4,6)\; (1,3)\; 2\; (1,5)\; 6\; (3,5)\; 4$ & 2 & 6\\
38 & $\widehat E_7,\widehat D_5$ & $(3,5,6)\; 4\; (2,4)\; 3\; 1\; (1,4)\; 3\; 2$ & 8 & 24\\
39 & $\widehat D_6,\widehat A_3$ & $4\; 2\; (1,3)\; (2,4)\; (1,3)\; 4\; 2$ & 8 & 8\\
40 & $\widehat D_4,\widehat A_1$ & $2\; 2\; (1,1)\; 2\; 2$ & 2 & 2\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
First suppose there are two red components. The symmetric cases
of Appendix~\ref{sec:corners}--\ref{sec:short} leave just the
five pairs in the table. Each fails the pairing condition.
Indeed opposite rows lie in different red components, and in
Nos.~37--40 the two components have different sizes. In No.~36
only the two copies of vertex $5$ have opposite rows.

If the red diagram is connected, the double has isomorphic red
components, and the only possibility in the table is No.~36.
Section~\ref{sec:joint} excludes this case. Hence the rows of
the double can all be paired. Specializing the two copies to
equal variables gives $(x^A+x^B)^C=\one$ for the original pair,
so the rows of $C$ can all be paired by \eqref{eq:row-test}.

For Nos.~37 and~40 we have $A^2=B^2$. Nos.~38 and~39 fall
under case (2) of Lemma~\ref{lem:two-diagrams}, and No.~36
under case (3). This gives the periods $e$ by Section~\ref{sec:joint}.
To compute $h$, recall that every nonzero eigenvalue of $A|_K$
occurs on both red components. In Nos.~39 and~40 the second
component has spectrum contained in $\{0,\pm2\}$, so $h=e$
by Theorem~\ref{thm:weights}.

In Nos.~36--38 the only additional denominator is three.
For No.~36 this follows from the spectrum on $K$ in
Section~\ref{sec:kernel}. In Nos.~37 and~38 the second red
component is a six-cycle or a path of length three with paired
leaves. In either case $\cos(\pi t/3)$ is a $1/2$-eigenfunction
of the normalized walk, where $t$ is distance from the root
on the cycle and the level on the path. It is nonzero at the
root. The common projection of Appendix~\ref{sec:four-corners}
therefore gives the eigenvalue $1$ on $K$.
\end{proof}

\subsection{Products for the five exceptional quivers}\label{sec:products}

At a pair of vertices with $C_i=-C_j$, the ordinary update
interchanges $x_i,x_j$ and multiplies both by
\[ J_{ij}(x)=\frac{E_i(x)}{x_i x_j},\qquad E_i(x)=x^{A_i}+x^{B_i}. \]
We use the transpositions of Section~\ref{sec:swap} to recover
the entire map $F^h$ from the factors $J_{ij}$ omitted in the
modified system.

We follow Table~\ref{tab:affine-periods}, with
bars on the second red component. For each set $\mathcal I$ of disjoint
pairs in the next table, we choose the coloring in which all
paired vertices have color one. Reversing
the coloring replaces $F$ by $F^{-1}$ and leaves $g_1$ unchanged,
since $c,h,q_v$ are unchanged and $g_1=e^{h q_v c}$ on the
positive torus.

Let $S$ update color zero as usual. On color one let $R$ transpose
the chosen pairs and mutate the remaining vertices. Define
\[ G=R\circ S,\qquad P_0=\prod_{\{i,j\}\in\mathcal I}J_{ij},\qquad P_k=P_0\circ G^k\quad(k\in\Z). \]
Since $P_0\circ R=P_0$ and $R,S$ are involutions, we need at
most four color updates to obtain the factors below.
\[ P_1=P_0\circ S,\qquad P_{-1}=P_1\circ R,\qquad P_2=P_{-1}\circ S,\qquad P_{-2}=P_2\circ R . \]

In the table $r$ is a period of the sequence $(P_k)$,
$\delta_*$ is the common label of the paired vertices,
$L=\tfrac12\sum_i\delta_i^2$ and $\rho=4h\delta_* /(Lr)$.
The last column gives $g_1$ in each case.
\begin{center}
\begin{tabular}{@{}clrrrrrl@{}}
\toprule
No. & Pairs in $\mathcal I$ & $\delta_*$ & $L$ & $r$ & $h$ & $\rho$ & $g_1$\\
\midrule
36 & $(5,\bar5)$ & 5 & 120 & 5 & 30 & 1 & $P_0P_1P_{-1}P_2P_{-2}$\\
37 & $(2,\bar2),(4,\bar6),(6,\bar4)$ & 2 & 24 & 2 & 6 & 1 & $P_0P_1$\\
38 & $(1,\bar4)$ & 4 & 48 & 4 & 24 & 2 & $(P_0P_1P_{-1}P_2)^2$\\
39 & $(4,\bar1)$ & 2 & 16 & 4 & 8 & 1 & $(P_1P_{-1})^2$\\
40 & $(3,\bar2)$ & 2 & 8 & 2 & 2 & 1 & $P_0P_1$\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:five-products}
For the five quivers above, the $P_k$ are Laurent polynomials
with nonnegative integer coefficients and $P_{k+r}=P_k$. Define
$Z=\prod_{k=1}^{r-1}P_k^{\rho(r-k)}$.
Then $g_1=\prod_{k=1}^r P_k^\rho$ and, for every $n\in\Z$,
\begin{equation}\label{eq:coordinate-product}
 \frac{(F^{n+h})_i}{(F^n)_i}
 =Z^{\delta_i}g_1^{\delta_i(2n+h-r+\epsilon_i)/2}.
\end{equation}
Only No.~39 requires a square root, namely $\sqrt{g_1}=P_1P_{-1}$.
\end{proposition}

\begin{proof}
For Nos.~36, 38 and~39, Section~\ref{sec:joint} gives $G^r=\tau$,
the half-turn. In Nos.~37 and~40 the pairs exhaust color one,
and $R$ interchanges the two monomials in each exchange sum
on color zero. Thus $S$ and $R$ commute and $G^2$ is the identity.
In every case $G^r$ preserves the chosen pairs and their exchange
sums, so $P_{k+r}=P_k$. The table gives $r\mid h$, and even
$2r\mid h$ in the three half-turn cases. Hence $G^h$ is the identity.

Like $S$, the map $R$ reverses the quiver. Indeed, the two mutations
omitted at each pair would create opposite arrows between vertices
of color zero, and the transposition reverses the arrows at the pair.
Thus each successive tuple is a cluster up to relabeling.
In this cluster $J_{ij}$ is the variable obtained by mutating
$i$, divided by the variable at $j$. The transpositions merely
permute the initial variables at the paired vertices, so Laurent
positivity gives the assertion about coefficients.

\step{Comparing the two systems}
For $x>0$ let $d_t$ be the difference of the ordinary and modified
layer logarithms, extended by zero off color $t\bmod2$. Thus
\[ (d_{2n+\epsilon_i})_i=\log\frac{(F^n(x))_i}{(G^n(x))_i},\qquad d_0=d_1=0. \]
By Lemma~\ref{lem:swap} the exchange ratios agree. Its proof
allows several pairs since each $e_i+e_j$ lies in $K$.
Dividing the two exchanges cancels $1+x^{-C_i}$ in
$E_i=x^{A_i}(1+x^{-C_i})$. At time $2k$ the modified system has just updated color zero.
The next transpositions preserve both $E_i$ and $x_i x_j$,
so we can evaluate the omitted factors on $G^k x$. We obtain
\[
 d_{t+1}-A d_t+d_{t-1}=
 \begin{cases}
 \displaystyle\sum_{\{i,j\}\in\mathcal I}(e_i+e_j)\log J_{ij}(G^k x)&t=2k,\\
 0&t=2k+1.
 \end{cases}
\]
Let $s_t=\delta^{\mathsf T}d_t$. Since $A\delta=2\delta$,
the second difference of $s_t$ is $2\delta_*\log P_k$ at
$t=2k$ and zero at odd times. Summing twice and grouping
indices modulo $r$ gives, for $\epsilon=0,1$,
\[
\begin{aligned}
 s_{2h+\epsilon}
 &=2\delta_*\sum_{k=1}^h(2h+\epsilon-2k)\log P_k\\
 &=\frac{2h\delta_*}{r}\sum_{k=1}^r(h+r+\epsilon-2k)\log P_k .
\end{aligned}
\]

\step{Recovering the coordinates}
Since $G^h$ is the identity, $(d_{2h+\epsilon_i})_i$
is $\log((F^h)_i/x_i)$. By \eqref{eq:additive-law}, this
logarithm divided by $\delta_i$ is constant on each color.
Each color contributes $L$ to $\sum_i\delta_i^2$, so the
two constants are $s_{2h}/L$ and $s_{2h+1}/L$.
In Nos.~36 and~39 the labels on color zero are even, and
in the other three cases those on color one are even. Thus
$q_v=2$ by the proof of Theorem~\ref{thm:affine-shear}.
Writing $J=(P_1\cdots P_r)^\rho$, our sum becomes
\[ s_{2h+\epsilon}/L=\log Z+\tfrac12(h-r+\epsilon)\log J . \]
Subtracting the two color formulas gives $\tfrac12\log J$,
which equals $\tfrac12\log g_1$ by \eqref{eq:additive-law}.
Hence $g_1=J$. Taking the difference at $n+h$ and $n$ in
\eqref{eq:additive-law}
now gives \eqref{eq:coordinate-product} for positive $x$.

In No.~39 the center $\bar3$ of the square has the same exchange
sum as $4,\bar1$. If $w_k$ is its value in $G^k x$, then
$P_k=w_{k-1}w_k/(x_4 x_{\bar1})$. The half-turn fixes the
center, so $w_{k+4}=w_k$ and $P_0P_2=P_1P_{-1}$.
This gives the square in the table. In the other four cases the parity of
$\delta_i$ on each color makes the exponent of $g_1$ integral.
The formulas therefore hold as rational identities.
\end{proof}

\appendix
\section{Comparing the four affine diagrams}\label{app:diagrams}

To prove Lemma~\ref{lem:two-diagrams} we first distinguish the
exceptional diagrams by their stationary masses. For paths and
cycles a common eigenfunction identifies the levels in all four
diagrams (Appendix~\ref{sec:large}). A comparison of rank-one
operators then gives both families of period eight.

\subsection{The four corners}\label{sec:four-corners}

Recall the roots $i\in X,j\in W$ and the four corners of
Section~\ref{sec:two-red}. For $\Lambda=\operatorname{diag}(\delta)$
the matrices
\[ L=\tfrac12\Lambda^{-1}A\Lambda,\qquad T=\tfrac12\Lambda^{-1}B\Lambda \]
are stochastic and commute. Both walks are reversible with
respect to the measure $\pi_v=2D_{vv}\delta_v^2$, of total mass
two. Each step interchanges the two sides of its diagram, so
$\pi(X)=\pi(Y)=\pi(W)=\pi(Z)=1/2$. In particular $\pi$ restricts
to a probability measure on each diagram. We take inner products
on diagrams with respect to $\pi$ and on corners with respect to
the conditional probabilities $\mu_v=2\pi_v$.

The arrows below give the direction of each transition. Thus $r$
maps functions on $Y$ to functions on $X$ by taking conditional
expectations. Horizontal steps are red and vertical steps blue.
Reverse transitions are adjoints. Commutation equates the two
routes between each pair of opposite corners.

\begin{equation}\label{eq:corners}
 \begin{array}{c@{\;}c@{\;}c}
 X &\xrightarrow{\quad r\quad}& Y\\[-1pt]
 \llap{$\scriptstyle p\,$}\big\downarrow && \big\uparrow\rlap{$\,\scriptstyle q$}\\[-1pt]
 Z &\xleftarrow{\quad s\quad}& W
 \end{array}
 \qquad\qquad
 \begin{aligned}
  rq^*&=ps^*,\\
  r^*p&=q^*s .
 \end{aligned}
\end{equation}

\step{Balanced classes}
A row class $H$ is balanced if $C\one_H=0$. For the original
matrices $A,B,C$ we continue to use the $D$-inner product. To establish case (1), it suffices to prove that
every class adjacent to an unbalanced one is balanced and has
indicator orthogonal to $N$. We explain why this also implies
$\Delta=0$. The rows of $A+B$ are constant on each class, so
in the product $\Delta=C(A+B)$ the terms from each balanced
class sum to zero. Thus the row of $\Delta$ at a vertex with
only balanced neighbors vanishes. Every other vertex itself
belongs to a balanced class. Its row of $C$ has an opposite by
Section~\ref{sec:rows}, so its row of $\Delta$ also vanishes
by Section~\ref{sec:two-red}.

We will often use the following sufficient condition. Suppose
we can identify $Y$ with $Z$ preserving labels and masses so
that $r=p$ has full column rank. Then \eqref{eq:corners} gives
$q=s$ and $q^*q=r^*r$. Corresponding vertices in $Y,Z$ have
opposite rows and equal diagonal entries of $D$. Every class
on this side is therefore balanced. Moreover, $r,s$ have full
column rank, so $\operatorname{im}A$ contains every vector
supported on $Y\cup Z$. The indicators of these classes are
therefore orthogonal to $N$, as required.

\step{A common eigenfunction}
For a vertex $v$ let $b_v=e_v/\pi_v$. Since $A_i=B_j$,
$A_j=B_i$ and $\delta_i=\delta_j$, reversibility gives
$Lb_i=Tb_j$ and $Lb_j=Tb_i$. Write $P^L_\lambda,P^T_\lambda$
for the orthogonal projections onto the respective
$\lambda$-eigenspaces, taking a missing eigenspace to be zero.
The commuting matrices $L,T$ agree on $b_i+b_j$, so only
common eigenvectors with equal eigenvalues occur in its
simultaneous spectral decomposition. Hence
\[ f_\lambda=P^L_\lambda(b_i+b_j)=P^T_\lambda(b_i+b_j). \]
For $\lambda\ne0$ the restrictions of $f=f_\lambda$ to the
four corners have equal norm. For instance,
$\lambda\|f_X\|^2=\langle f_X,rf_Y\rangle=\lambda\|f_Y\|^2$.
On each diagram the restriction of $f$ is the projection of
$b_v$ for its root $v$. Thus these four projections also have
equal norm. If $f\ne0$, then $\Lambda f$ belongs to $K$ and
$A\Lambda f=2\lambda\Lambda f$.

\subsection{Affine diagrams and their spectra}\label{sec:spectra}

Let $U$ be the adjacency matrix of a connected component of
either color. Since the indecomposable generalized Cartan matrix
$2I-U$ annihilates a positive vector, it is of affine type.
The classification \cite[Chapter~4, Tables Aff~1--3]{Kac} gives
the following bipartite possibilities, up to transposition.
In rank at least three we call an edge \emph{simple}, \emph{double} or \emph{triple}
when $U_{kl}U_{lk}$ is $1$, $2$ or $3$, respectively.

\begin{itemize}
\item Two vertices with entries $(2,2)$ or $(4,1)$, or an even
simple cycle of length at least four.
\item A \emph{path with terminal leaves}, described below.
\item A three-vertex path with one triple and one simple edge
or a five-vertex path with a double edge between the second
and third vertices. These are the affine $G_2$ and $F_4$
diagrams up to transposition.
\item The simple trees $\widehat E_6,\widehat E_7,\widehat E_8$
with arm lengths $(2,2,2),(1,3,3),(1,2,5)$, respectively.
\end{itemize}

A path with terminal leaves has levels $0,\ldots,m$,
$m\ge2$, with one vertex at each internal level and simple
edges between consecutive internal vertices. At each end there
is a single leaf joined by a double edge or a pair of leaves
joined by simple edges. The eigenvector equations give a common label $u$ on the
internal vertices. A leaf $k$ with neighbor $l$ has label
$U_{kl}u/2$.

The normalized walk on levels is the reflected simple random
walk $J_m$. It moves deterministically from an end and with
equal probability in either direction from an internal level.
The stationary masses are $1/m$ at internal levels and $1/(2m)$
at each end. Paired leaves share the incoming probability and the
stationary mass equally. On functions of the level $t$
the eigenvectors and eigenvalues are
\[ c_k(t)=\cos(k\pi t/m),\qquad \lambda_k=\cos(k\pi/m),\quad 0\le k\le m. \]
Their squared norms are one at $k=0,m$ and $1/2$ otherwise, by summing cosines over
a $2m$-cycle. For each pair of terminal leaves the difference of their indicators
is a zero eigenvector. These differences complete the eigenbasis.

A simple $2m$-cycle has uniform stationary measure and ordinary simple random walk.
On the distance from a chosen root we get the same reflected walk $J_m$.

For two vertices the eigenvalues of $U$ are $\pm2$. For
$G_2,F_4,E_6,E_7,E_8$ the characteristic polynomials of $U$,
after division by $t(t^2-4)$, are respectively
\[ 1,\quad t^2-1,\quad (t^2-1)^2,\quad t(t^2-1)(t^2-2),\quad (t^2-1)(t^4-3t^2+1). \]
One obtains these polynomials by expanding at a leaf. See also
\cite[\S6]{DE}.
Thus for eigenvalues $2\cos(\pi r)$ with $0<r<1$ the reduced
denominators of $r$ are respectively
$\{2\},\{2,3\},\{2,3\},\{2,3,4\},\{2,3,5\}$.
Transposition preserves the spectra.

In the rest of this appendix we omit the hats on the affine types and call
$F_4,E_6,E_7,E_8$ the \emph{exceptional types}. All other diagrams
are stars, paths with terminal leaves or cycles. Stars include
the two-vertex diagrams, $G_2$ and the paths with $m=2$.

\subsection{The masses of the four corners}\label{sec:corners}

The \emph{profile} of a corner is the list of its conditional
masses up to a common factor and permutation. On either side
of a star, path or cycle the largest mass is at most four times
the smallest. Indeed the mass of a leaf of a star is the product
of its two edge entries divided by four. For a path the masses
are proportional to $4,2,1$ at an internal vertex, a single
terminal leaf and a member of a terminal pair, respectively.

The exceptional profiles follow from $\mu_v\propto D_{vv}\delta_v^2$.
For $F_4$ the labels along the path are proportional to
$(1,2,3,2,1)$ or $(2,4,3,2,1)$ according to the orientation
of the double edge. On a simple arm the labels decrease linearly
from the center to zero one step beyond the leaf. Thus we obtain
\[
\begin{array}{c@{\qquad}cc}
\toprule
\text{Type}&\text{One side}&\text{Other side}\\
\midrule
 F_4 &(9,2,1)&(2,1)\\
 E_6 &(9,1,1,1)&(1,1,1)\\
 E_7 &(9,9,4,1,1)&(4,1,1)\\
 E_8 &(36,16,4,4)&(25,16,9,9,1)\\
\bottomrule
\end{array}
\]

When naming the corners below we may interchange $A,B$. This
negates $C,\Delta$ and preserves the row classes, $K,N$ and
$A|_K=B|_K$. In the first profile of each row the largest mass exceeds
four times the smallest. The profile therefore determines both
incident diagrams.
Take this corner as $X$, independently of the roots. For $E_8$
either profile determines the type, so all four diagrams are
$E_8$. If $P=R$ the two copies pair vertex by vertex, giving
case (1). Otherwise we have case (3).

For $F_4$ the masses distinguish the vertices of $X$ and their
labels determine the orientation of the double edge. Matching
$Y,Z$ by mass gives $r=p$ of full column rank since the ends
lead to different neighbors. For $E_6$ match $Y,Z$ by the
adjacent leaf in $X$. All six vertices in $Y\cup Z$ have label equal to two thirds
of the central label. The three leaf rows give full column rank,
so again the matching argument applies.

For symmetric pairs in type $E_6$, consider the blue incidence
matrix from $W$ to $Y$. Its column Gram matrix is $4q^*q=4r^*r$
since the labels on $Y$ agree. It has diagonal two and all
other entries one. Thus the three columns are indicators of
two-element sets meeting pairwise in one point. They have a
common point or form a triangle. The first gives another $E_6$
and pairs all rows by matching centers and leaves. The triangle
gives the six-cycle of No.~37.

We treat $E_7$ together with paths of length four in
Appendix~\ref{sec:short}. For the next subsection we return to the
original naming and assume that none of the diagrams is exceptional.

\subsection{A common eigenfunction on paths and cycles}\label{sec:large}

Suppose $f_\lambda\ne0$ for some $\lambda\in(0,1)$ and choose
the largest such $\lambda$. No diagram can be a star. On a path
rooted away from its midpoint we number the levels from the nearer
end. On a cycle or a path rooted at its midpoint we use distance
from the root. In each case the root is at a level $a<n/2$ and
the walk on the levels $0,\ldots,n$ is $J_n$.

Functions of the level form an invariant subspace. It contains
the root vector $b_v$ unless $v$ is one of two leaves at an end.
In that case the orthogonal component of $b_v$ is a multiple
of the leaf difference, with eigenvalue zero. Thus the largest
eigenvalue in $(0,1)$ seen at the root comes from the first
cosine mode of $J_n$, since $\cos(\pi a/n)>0$. In particular $n\ge3$ and
\[ \lambda=\cos(\pi/n),\qquad f_\lambda(t)=2\cos(\pi a/n)\cos(\pi t/n). \]
The eigenvalue determines $n$ and the squared norm
$2\cos^2(\pi a/n)$ of the projection determines $a$.
Both are common to all four diagrams by Appendix~\ref{sec:four-corners}.
Strict monotonicity of the cosine on $[0,\pi]$ now gives each
vertex the same level in its red and blue diagrams.

\step{Pairing the internal vertices}
Each diagram has one or two vertices at each internal level.
This number is common to all four diagrams, since each corner
contains an internal level. For $1\le t\le n-2$ write $R_t,B_t$
for the red and blue matchings from level $t$ to level $t+1$.

Compare red--blue and blue--red walks from level one back to
level one. Both reach level zero with probability $1/2$ and
then exit uniformly onto level one of the other red component.
Indeed, with one vertex per internal level the exit is forced,
even when the end is forked. With two vertices the root is
unique in its diagram and the two exits are equiprobable.
The two routes through level two must therefore end at the
same vertex. Thus $\sigma_1=R_1^{-1}B_1=B_1^{-1}R_1$ is an
involution.
Define $\sigma_{t+1}=R_t\sigma_tR_t^{-1}$. Comparing walks from
$t$ to $t+2$ gives $B_{t+1}R_t=R_{t+1}B_t$ for $1\le t\le n-3$,
so induction gives
\[ B_t=R_t\sigma_t=\sigma_{t+1}R_t\qquad(1\le t\le n-2). \]
At the ends compare the two routes from $2$ to $0$ and from
$n-2$ to $n$. Conditional on moving toward the end, the first
steps lead to partners by the matching identity. Commutation
therefore equates the red terminal distribution from one partner
with the blue distribution from the other. This also covers
$n=3$, when there is just one internal matching.

Each pair shares an internal neighbor, one by a red edge and
the other by a blue edge. On both edges the transition probability
is $1/2$ in each direction. Reversibility gives equal masses,
and integrality forces both entries of each edge to be one,
giving equal labels. Thus the paired vertices have equal diagonal
entries of $D$ and opposite rows of $C$. In particular their
rows in $\Delta$ vanish.

When there are two vertices per internal level, we call the two
chains of internal vertices the \emph{branches}. The vertices at
level zero are the two roots. In a red component the two
vertices at level $n-1$ have no common red neighbor at $n-2$.
They have a common red neighbor at $n$ precisely for a cycle.
The rows of $A^2$ and $B^2$ at level $n-1$ agree. Hence the
entry for these two vertices is positive for red exactly when
it is positive for blue. Their blue terminal distributions are
the red ones of their partners in the other red component.
Thus the two red components pass the same test, and so do the
two blue components. All four diagrams are cycles or all are paths.
For cycles the two farthest vertices also pair.

Only leaves of the original paths can now belong to an unbalanced
class. Indeed, paired vertices cancel in their class. A leaf has
neighbors at just one level, whereas an internal vertex has
neighbors at two. A midpoint at level zero is adjacent to level
one, distinct from the level $n-1$ adjacent to the outer leaves.
Every vertex adjacent to a leaf has a red leaf as a neighbor,
so its coordinate vector is a multiple of a column of $A$.
The same holds for all members of its class, since their rows
have the same support. The criterion of Appendix~\ref{sec:four-corners}
gives case (1). For symmetric matrices the red leaves at each end occur in pairs.
Their common red neighbor determines their common blue neighbor
by the terminal distributions, so we can match them with the two
leaves at the paired vertex.

\step{Constant transitions}
If $f_\lambda=0$ for all $\lambda\in(0,1)$, the cosine formula leaves
only stars, four-cycles and paths of length four rooted at the
midpoint. For stars and four-cycles every transition is
\emph{constant}, meaning that each row is the conditional
distribution on the destination. Suppose all four transitions are
constant.

We claim that all vertices of one color have the same label.
If $Y$ or $Z$ has at least two vertices, then each of $X,W$
is a singleton or forms a four-cycle with that corner. The
labels are constant on each of $X,W$ and agree at the roots.
If $Y,Z$ are singletons with the same label, the claim already
holds. Otherwise they are singletons with unequal labels. Let
$a$ be the smaller one. For each $v\in X\cup W$ the larger of
the two outgoing entries is $2\delta_v/a$. It is at least two,
since the other entry is a smaller positive integer, and at
most the edge product $4\mu_v$. Thus any corner among $X,W$
with more than one vertex consists of two vertices of mass
$1/2$ and label $a$. Again the labels agree at the roots.

Let $H$ be a color class with common label $u$. Since the
transitions are constant, the rows of $C$ on $H$ agree up to
sign. Thus $H$ is a single row class. It is balanced because
$C\delta=0$ and $C$ sends vectors supported on the two colors
to vectors with disjoint supports. Moreover,
$A(\delta\one_{H^c})=2u\one_H$, with entrywise multiplication,
so $\one_H\perp_D N$. This proves case (1).

For symmetric matrices a diagram with constant transitions
joins two singletons, a singleton and four leaves, or two pairs.
When opposite corners have equal sizes we can match their
vertices to pair all rows. The only remaining possibility consists
of two opposite singletons, each joined to four leaves on one
side and to a singleton on the other. This is No.~40.

\subsection{The two families of period eight}\label{sec:short}

It remains to treat paths of length four rooted at the midpoint
and diagrams of type $E_7$. In both families the only freedom
in comparing two transitions comes from a pair of vertices of
equal mass. We first give the argument common to the two families,
then identify the pair and verify the hypotheses in each case.

On $Y$ decompose the space of functions as $U\oplus\R v_Y$,
where $U$ consists of functions constant on the distinguished
pair and $v_Y$ is the normalized difference of their indicators.
On $Z$ we have the analogous decomposition, with the first
summand identified isometrically with $U$. If $Z$ is a singleton,
there is no difference line and we take $v_Z=0$.

We verify below in each family that $r_0$ is injective and that
\[ r|_U=p|_U=r_0,\qquad q|_U=s|_U=q_0,\qquad r_0^*r_0=q_0^*q_0 . \]
We also check the following properties of the four vectors
$\rho_r=rv_Y$, $\rho_q=qv_Y$, $\rho_p=pv_Z$ and $\rho_s=sv_Z$.
Each is orthogonal to the image of $U$ in its corner, and each
nonzero vector has norm $1/\sqrt2$.
both nonzero. Substituting the decompositions into
\eqref{eq:corners} leaves just two equations,
\[ \rho_r\rho_q^*=\rho_p\rho_s^*,\qquad \langle\rho_r,\rho_p\rangle=\langle\rho_q,\rho_s\rangle , \]
where $\rho^*$ denotes the functional $v\mapsto\langle\rho,v\rangle$.

If $\rho_q\ne0$, the two nonzero rank-one factorizations
differ by a scalar and its reciprocal. Equality of norms forces
this real scalar to be $1$ or $-1$. Thus
$(\rho_p,\rho_s)=\pm(\rho_r,\rho_q)$. After interchanging the
distinguished vertices of $Z$ if necessary, we have $r=p$ and
$q=s$. Since $r_0$ is injective in both families and $\rho_r$
is nonzero and orthogonal to $r_0 U$, the map $r$ has full
column rank. The identification preserves masses and labels,
so Appendix~\ref{sec:four-corners} gives case (1).

If $\rho_q=\rho_s=0$, the only condition is
$\rho_r\perp\rho_p$. This gives case (2).

\step{The midpoint}
Choose $r$ from a path with midpoint in $X$. Its mass is $1/2$
and the two terminal groups have mass $1/4$ each. The corner
$Y$ consists of two vertices of equal mass. Here $U$ is the space
of constants, so the three identities on $U$ hold automatically.
The image of $v_Y=(1,-1)$ under $r$ is zero at the midpoint
and has opposite signs of magnitude one on the terminal groups.

If $|W|\ge3$, the diagram on $W,Y$ is also a path rooted at
its midpoint. The only diagram with constant transitions and
at least two vertices on both sides is a four-cycle.
Both $r$ and $q$ are injective on the space of functions on $Y$.
Hence $ps^*=rq^*$ has rank two, ruling out a constant transition
on either side of $Z$. All four diagrams are therefore paths
rooted at their midpoints. The internal edges give the same
labels on $Y,Z$. Since $\rho_q\ne0$, we obtain case (1).
For symmetric matrices we pair the midpoints and match the
two leaves in each terminal group with their counterparts.

If $|W|\le2$, both $q,s$ are constant since $W$ contains a root
and a midpoint corner has at least three vertices. The labels in $W$ equal the
midpoint label $u$ by the root condition and the four-cycle
when $|W|=2$. There are two possibilities.

\begin{itemize}
\item If $p$ is constant, $Z$ is a singleton. The masses in $X$
are multiples of $1/4$, so each terminal group is a single leaf.
The two edges from the leaves to $Z$ are simple. Thus the leaves
have a common label $v=u/2$ or $u$, and $Z$ has label $2v$.
\item Otherwise $Z$ is a uniform pair. On the leaves, $\rho_r$ and
$\rho_p$ take the values $\pm1$, each sign on mass $1/4$.
Orthogonality forces the four sign pairs to have equal mass
$1/8$. Thus there are four leaves of
label $u/2$ and the partitions are unique up to permutation.
The symmetric case occurs for $|W|=2$, giving No.~39.
\end{itemize}

\step{Type $E_7$}
Take $X$ of profile $(9,9,4,1,1)$. The two incident diagrams
have type $E_7$. The labels on $X$ are $(3,3,2,1,1)$ and those
on $Y,Z$ are $(4,2,2)$ up to common scaling. The distinguished
pairs have label two in $Y,Z$, so $U=\{(a,b,b)\}$. Each vertex of label three leads
to the center and one vertex
of label two with probabilities $2/3,1/3$. The short leaf
leads to the center and each long leaf to a vertex of label
two. Thus $r_0=p|_U$ is injective. The image of $(0,1,-1)$
takes values $\pm1/3$ at the two vertices of label three,
zero at the short leaf and $\pm1$ at the long leaves. It is
orthogonal to $r_0 U$ and its squared norm is half that of $(0,1,-1)$.

The profile $(4,1,1)$ on $Y,Z$ permits only another $E_7$ or
a path of length three with paired leaves on this side. Indeed
the mass $2/3$ forces length three on a path, and no star or
cycle has this profile. The size of $W$ determines the same
choice for $q,s$. For $E_7$ the masses in $W$ determine the
values of $q(a,b,b)=s(a,b,b)$ as in $X$. On a path both maps
give $(a+b)/2$ at the internal vertex in $W$ of mass $2/3$
and $a$ at the terminal level. They kill the leaf differences.

The two-step walks on $U$ are reversible with masses $2/3,1/3$.
It suffices to compare the return probabilities at the vertex
of label four. These are $1/4+(3/4)(2/3)$ on $E_7$ and
$1/2+(1/2)^2$ on a path. Both are $3/4$, so $r_0^*r_0=q_0^*q_0$.

For another $E_7$ we have $\rho_q\ne0$, so the first case of
the rank-one argument applies. Matching the arms pairs all rows. For two
paths, match the centers in $Y,Z$ and the other vertices by
their neighbors of label three. The two images
in $X$ now agree at the vertices of label three. Since these
vertices and the long leaves contribute equally to the squared
norm, orthogonality forces the long leaves to be interchanged.

The internal vertex in $W$ has label four. Its terminal level
is a pair of leaves of label two or a single leaf of label two
or four. Only the pair gives symmetric matrices, namely No.~38.

\step{Opposite rows and the spectrum on $K$}
It remains to check case (2), where $\rho_q=\rho_s=0$.
In the midpoint family the row of $C$ at every vertex of $W$
is opposite to the row at the midpoint. In type $E_7$ the two centers have
opposite rows, since their incident edges agree in multiplicity
and differ only in color.

For either edge color the two components are nonisomorphic.
In the midpoint family one is a star or a four-cycle. If both
are stars, they have three and two leaves, respectively.
In type $E_7$ the other component is a path of length three.
Each nonzero eigenvalue $\lambda$ on $K$ occurs on both red
components. Indeed $Aw=Bw=\lambda w$ precludes a nonzero $w$
supported on just one component, since $B$ interchanges them.
The spectra in Appendix~\ref{sec:spectra} now give case (2).
This completes the proof of Lemma~\ref{lem:two-diagrams}.

\subsection{The ten pairs with period greater than two}

\begin{corollary}\label{cor:ten}
Up to simultaneous relabeling and interchange of $A,B$, exactly ten
affine--affine pairs have periodic exchange ratios with $e>2$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Diagrams & Number of pairs & $e$ & $h$\\
\midrule
Path of length four rooted at its midpoint & 6 & 8 & 8\\
Two diagrams of type $\widehat E_7$ & 3 & 8 & 24\\
Four diagrams of type $\widehat E_8$ & 1 & 10 & 30\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
By Section~\ref{sec:joint}, $e>2$ excludes a connected red
diagram. Thus only the two families of Appendix~\ref{sec:short}
with $\rho_q=\rho_s=0$ and the pair of type $E_8$ in
Section~\ref{sec:diagrams} remain. For a midpoint with two leaves
we choose $v=u/2$ or $u$ and $|W|=1$ or $2$ independently.
With four leaves only $|W|$ varies. In type $E_7$ we have three
choices for the terminal level in $W$.

To recover the matrices, a transition of probability $t$ from
$k$ to $l$ gives entry $2t\delta_k/\delta_l$, with
$D_{kk}\propto\mu_k/\delta_k^2$. For every midpoint choice
adjacent labels have ratio $1,2$ or $1/2$. Steps of probability
$1/2$ go to a label at most as large, and those of probability
$1/4$ go to leaves of half the label. All other steps are
deterministic. This proves integrality in all six cases at once.
In type $E_7$ only the red and blue edges incident to a
singleton terminal level in $W$ can be double. The remaining edges, including
all those for $E_8$, are simple. The transition identities
prove commutation, and we have identified opposite rows in
each construction.

The midpoint examples have $7,8,10$ or $11$ vertices, those of
type $E_7$ have $13$ or $14$, and the $E_8$ example has $18$. For $d=7,8$
the primitive label $1$ occurs twice for $v=u/2$ and $d-1$
times for $v=u$. For $d=13$ the label $4$ occurs three or
four times. Thus all ten pairs are distinct.

Section~\ref{sec:chars} gives $e$ and Theorem~\ref{thm:weights}
gives $h$. The additional denominator three for $E_7$ comes from
the path of length three as in Proposition~\ref{prop:opposite},
and for $E_8$ from the spectrum on $K$ in Section~\ref{sec:kernel}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}

The author used ChatGPT pro 6.0 and Astra 6.3 to explore arguments, check proofs and references, and edit the manuscript. 
The author takes responsibility for its content.

\end{document}